\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable,geometry,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newcommand{\Q}{\mathbb Q}

\newcommand{\W}{\mathcal W_2}
\newcommand{\T}{\mathcal T_2}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}
\title{Sharp tolerance redistribution for ternary Boolean compression capacity}
\author{Robert Barritz\\[3pt]{\small Prepared with substantive AI assistance}}
\date{Preprint, edition 5\\26 October 2026\\[4pt]{\small DOI: \href{https://doi.org/10.5281/zenodo.23654157}{10.5281/zenodo.23654157}}}
\begin{document}
\maketitle
\begin{abstract}
We study how the least observable total cost needed to force a specified
ternary compression error changes when the eight error tolerances are
redistributed. The sources are nonnegative Boolean costs realized at ordinary
treewidth at most two; the approximating class is the sum of two independent
hidden-variable stars. We distinguish conservation of a freely chosen
tolerance total from conservation of a prescribed numerical total. In the
latter problem we obtain a sharp five-piece change law as a supremum over
the unchanged common observable floor. Its extreme values are attained at
floor zero by positive rational profiles below half the tolerance total,
and approached there from half the total onward; every rational interior
value remains attainable. The middle regimes follow from elementary upper prices indexed
by the largest tolerance and a bound on the cost remaining above the floor.
We also give sharp signed change bounds when moved mass, coordinate changes
and a simultaneous floor change are constrained. A shared-domain optimization
argument links the compact capacity formula used here to the published
fixed-profile formula. The results are conditional on that capacity theorem
and its stated graph-realization and distance premises.
\end{abstract}

\noindent\textbf{Status and human assessment.}
These are AI-assisted candidate results under AIM-R v2.6\cite{aimr},
with the conditional premises stated below. No human mathematician has
examined this work. The author's project reading is non-specialist reading,
not mathematical verification. No proof-assistant formalization is supplied.
Edition-specific reviews and their limits are recorded in the accompanying
Public Research Assurance Record. Repository publication is distinct from
mathematical verification.

\tableofcontents
\newpage
\section{Why redistribution changes a cost requirement}
\label{intro:question}

A network can reproduce a boundary cost exactly and yet be expensive to
compress further. The approximation/capacity theorem in\cite{acap} measures
this obstruction for three Boolean boundary variables: it gives the least
total cost of a width-two response whose distance from two independent
hidden-variable stars reaches a prescribed level. That is a question about
one fixed tolerance profile. Here we ask how its answer changes when the
tolerances are reassigned between boundary states.

The distinction is useful even before the general formulas are introduced.
For one exact example, changing the tolerance vector from
\[
 (2,14,4,2,4,2,2,2)\quad\hbox{to}\quad(1,13,4,2,4,2,3,3)
\]
preserves its total of $32$. The observable floor rises from $12$ to $13$,
but the least source total falls from $144$ to $136$. Some states are allowed
less error and others more. This does not contradict monotonicity under a
componentwise increase of tolerances or floors. Section~\ref{ex:worked}
derives both optima and verifies the attaining responses directly.

There are two different extremal questions. One can require the two
tolerance totals to agree while allowing their common numerical value to
vary across examples. A suitable starting profile can then be scaled to
accommodate a prescribed finite change. Alternatively, one can prescribe
the numerical total $T$ before choosing either profile. Scaling is then
unavailable. The latter restriction produces the nonattainment and the
three middle regimes that are the main concern of this paper.

\paragraph{Related sensitivity questions.}
Tolerance analysis also studies which parameter changes preserve an LP
solution or cover several optimal bases; see Borgonovo--Buzzard--Wendell,
Curry--Lee--Ma--Serban and Hlad\'ik\cite{borgonovo,curry,hladik2026}.
Here we compare two separately minimized response-cost problems under a
conserved tolerance budget. The transfer and parametric-optimization tools
are standard; the contribution claimed here is the model-specific sharp
change laws and their attainment boundaries. The support records the
bounded literature screen and remaining source-access limits.

\subsection{Model and parameters}
\label{intro:model}

A Boolean unary/pair-cost network has a finite set of variables and finite
nonnegative rational factors on sets of at most two variables. With three
visible variables $x$ and hidden variables $y$, its response is
\[
 F(x)=\min_y\sum_e\theta_e((x,y)|_e),
 \qquad x\in\{0,1\}^3.
\]
The interaction graph has an edge for each genuine combined binary factor:
its mixed difference is nonzero, so it cannot be absorbed into unary costs
and a constant. Ordinary treewidth at most two means that this graph has a
tree decomposition with bags of at most three vertices. Let $\W$ be the
response class of such networks. All absolute costs, including constants,
are retained.

Let $\T$ be the responses of two independent three-arm stars. Each of two
hidden Boolean variables interacts separately with each visible variable;
there is no hidden--hidden edge and no direct visible-pair factor.
Nonnegative unary and constant factors are allowed. This is a literal
response class, not the class of all graphs with two hidden variables.
Its within-width-two resource interpretation uses\cite{compression}.

For a positive rational tolerance vector $\eta$ define
\[
 \Gamma_\eta(F)=\inf_{G\in\T}\max_x
          \frac{|F(x)-G(x)|}{\eta_x},\qquad
 \Phi(\eta,b)=\min\left\{\sum_xF(x):F\in\W,
             \ \Gamma_\eta(F)\ge1,\ F(x)\ge b\right\}.
\]
Here $b\in\Q_{\ge0}$ is an observable floor. It does not constrain the
individual primitive factor cells. The imported capacity theorem gives a
rational minimizer with error exactly one and minimum entry exactly $b$;
the superlevel definition is used to derive lower bounds without assuming
that exact-gap attainment in advance. A requested gap $g>0$ in raw
tolerances $\tau$ is absorbed by $\eta=g\tau$.

For two profiles set
\[
 h=\eta'-\eta,\qquad
 m(h)=\tfrac12\sum_x|h_x|,\qquad
 D=\Phi(\eta',b+\delta)-\Phi(\eta,b).
\]
We always impose $\sum_xh_x=0$. Thus $m(h)$ is both the mass removed from
the decreasing coordinates and the mass added to the increasing ones.
The number $a$ bounds this moved mass. An optional coordinate-change bound
is $\max_x|h_x|\le B$; it is not an upper bound on the entries of $\eta$.
All parameters in rational-attainment statements are rational. Negative
floor changes are allowed only when both endpoint floors are nonnegative.

The objective $\Phi$ is a minimum \emph{total} response cost. A largest
coordinate used in its proof is a largest \emph{tolerance}; neither is the
peak observable cost studied in\cite{acap}. We occasionally extend the
explicit scalar formula to nonnegative tolerances for limiting arguments.
Zero tolerances in that extension never define a weighted norm.

\subsection{Results and the proof mechanism}

For a prescribed total $T>0$, an unchanged common floor, and no binding
coordinate cap, the sharp modulus of $D$ is
\[
 M_T(a)=
 \begin{cases}
 7a,&0\le a\le T/2,\\
 (14T+7a)/5,&T/2\le a\le17T/24,\\
 (32T+3a)/9,&17T/24\le a\le11T/15,\\
 (58T+9a)/17,&11T/15\le a\le7T/8,\\
 31T/8,&a\ge7T/8.
 \end{cases}
\]
The exact positive rational change range is closed below $a=T/2$ and
open from that value onward. The common floor is unchanged within each
pair but may vary when the extremum is taken. This does not assert the
same sharp value at each separately prescribed positive floor.

The compact capacity formula is a minimum of a few admissible upper
prices. At zero floor, averaging selected prices eliminates private
coordinates and bounds capacity by a function of the largest tolerance.
Subtracting $8b$ then leaves a residual that is costly unless the starting
profile is concentrated. Movement limits the decrease of its largest
coordinate. The two estimates meet at three successive affine envelopes,
and explicit limiting families attain all three. A separate positive
transfer family attains the first regime. This proves both the sharp
values and why their endpoints change from closed to open.

Before that argument, Section~\ref{cap:section} states the compact formula
and explains its admissibility thresholds. The proof linking it to the
published formula is in Appendix~\ref{bridge:section}.
Section~\ref{mod:section} proves the fixed-numerical-total modulus. Section~\ref{red:section} contrasts it with the conserved-total problem of free numerical size, including moved-mass and coordinate-change bounds and a simultaneous floor change. Detailed comparisons of the
attaining families are placed in a mathematical appendix, not left to
software output.

\subsection{Relation to established methods}

Sensitivity of optimized values, affine regions of parametric linear
programs, and worst-case perturbation analysis are established subjects;
see, for example,\cite{hadigheh,hladik}. Moving mass from small to large
coefficients is likewise a standard finite-alphabet optimization under a
total-variation budget\cite{tzortzis}. We use these ideas rather than claim
them as new general methods. The contribution here is the exact change
law for this specified nonnegative compression-capacity function, its
fixed-total breakpoints, and its rational attainment distinctions.

The latent-variable and supermodular-cone literature supplies important
structural antecedents\cite{seigal,sonthalia}. Our graph and distance
premises enter through the published RT capacity and compression results,
which remain candidate theorems at their stated assurance levels. This
paper does not re-prove their arbitrary-size graph classification.
Nor does it claim a new empirical application, a generic approximation
theory, or worldwide priority based on an unsuccessful literature search.

% Publication-style source fragment. Input after the model section.
% No document class, packages, theorem declarations or bibliography here.
\section{The floor-capacity formula}\label{cap:section}

The capacity \(\Phi(\eta,b)\) is a minimum of total observable costs,
not a maximum-entry cost. Its formula has a useful interpretation.
In one parity orientation, an optimum either keeps every high-parity
entry above its tolerance, or lowers one specified high entry below
that threshold. There are two cases of the first kind and eight of the
second. The formula below assigns an exact price to each case.
Only the least price is the capacity.

\subsection{Paired coordinates and effective tolerances}

Write the four even rows and their complements as
\[
 (e_0,e_1,e_2,e_3)=(000,011,101,110),\qquad
 (\bar e_0,\bar e_1,\bar e_2,\bar e_3)=(111,100,010,001).
\]
The bar always means bitwise complementation.
For \(\varepsilon\in\{0,1\}\), let
\(e_i^\varepsilon=e_i\oplus(0,0,\varepsilon)\), and put
\[
 A_i^\varepsilon=\eta_{e_i^\varepsilon},\qquad
 B_i^\varepsilon=\eta_{\bar e_i^\varepsilon},\qquad
 T=\sum_x\eta_x.
\]
Thus \(A^\varepsilon,B^\varepsilon\) are paired banks of effective
tolerances. The index \(i\) always pairs complementary rows; it is
not a numerical ordering of the costs. In this section \(b\) denotes
the observable floor. Actual low and high response costs will be denoted
by \(u_i,v_i\), so no response coordinate is also called \(b\).

For each orientation define the pair demands
\begin{equation}
 w_i^\varepsilon=B_i^\varepsilon+
             \frac12\sum_jA_j^\varepsilon-A_i^\varepsilon,
 \qquad m_\varepsilon=\min_iw_i^\varepsilon,
 \qquad m_* =\max(m_0,m_1).                       \label{cap:demands}
\end{equation}
Their sum is \(T\). For distinct \(i,j\), with other indices \(k,l\),
\[
 w_i^\varepsilon+w_j^\varepsilon
   =B_i^\varepsilon+B_j^\varepsilon+
      A_k^\varepsilon+A_l^\varepsilon>0.
\]
At most one demand can therefore be nonpositive. This small observation
is responsible for much of the simplification below.

\subsection{The two kinds of price}

Call an orientation \emph{unclipped} when all its high costs satisfy
\(v_i\ge B_i^\varepsilon\). Its exact price is
\begin{equation}
 \mathsf U_\varepsilon(\eta,b)=
 \max\{5T-4m_\varepsilon,\
        4(T-m_\varepsilon)+2b,\
        T+(-m_\varepsilon)_++8b\}.                  \label{cap:unclipped}
\end{equation}
The three expressions impose, respectively, a pair-demand bottleneck,
that bottleneck together with the floor, and a lower bound on the
high-parity total. Appendix~\ref{bridge:section} proves each lower bound
and constructs one table attaining their maximum. It also proves that
\eqref{cap:unclipped} equals the thirteen-term unclipped expression in
the published floor-capacity theorem. No cancellation of its displayed
terms is being assumed.

All three terms decrease as \(m_\varepsilon\) increases. Hence the
better unclipped orientation has the single price
\begin{equation}
 \mathsf U(\eta,b)=
 \max\{5T-4m_*,\ 4(T-m_*)+2b,\ T+(-m_*)_++8b\}.
                                                               \label{cap:merged-U}
\end{equation}

For a specified high index \(k\), set
\[
 I_k=\{0,1,2,3\}\setminus\{k\},\qquad
 p_{\varepsilon k}=\sum_{i\in I_k}A_i^\varepsilon,
 \qquad d_{\varepsilon k}=p_{\varepsilon k}-A_k^\varepsilon,
\]
and, for \(i\in I_k\), define
\[
 J_{\varepsilon k,i}=B_i^\varepsilon+
                              p_{\varepsilon k}-A_i^\varepsilon,
 \quad G_{\varepsilon k}=\sum_{i\in I_k}J_{\varepsilon k,i},
 \quad r_{\varepsilon k}=\min_{i\in I_k}J_{\varepsilon k,i}.
\]
The three \(J_{\varepsilon k,i}\) are positive, whereas
\(d_{\varepsilon k}\) can have either sign. A table with
\(v_k\le B_k^\varepsilon\) can obey the floor only if
\(b\le B_k^\varepsilon\). Under precisely this eligibility condition,
its exact clipped price is the following maximum. In this display only,
write $G=G_{\varepsilon k}$, $r=r_{\varepsilon k}$ and
$d=d_{\varepsilon k}$:
\begin{equation}
\begin{aligned}
 \mathsf C_{\varepsilon k}(\eta,b)=\max\{&
    5G-7d+b,\quad 5G-4r-3d+5b,\\
  &2G-r+11b,\quad(3G+23b)/2\}.
\end{aligned}\label{cap:clipped}
\end{equation}
Set this price to \(+\infty\) when \(b>B_k^\varepsilon\).
Equality at an eligibility threshold is included.

\begin{theorem}[Floor-capacity law in compact form]
\label{cap:compact-theorem}
For positive rational effective tolerances \(\eta\) and rational
\(b\ge0\),
\begin{equation}
 \Phi(\eta,b)=
 \min\bigl\{\mathsf U(\eta,b),\
      \mathsf C_{\varepsilon k}(\eta,b):
             \varepsilon\in\{0,1\},\ k\in\{0,1,2,3\}\bigr\}.
                                                               \label{cap:formula}
\end{equation}
Every finite alternative admits a rational width-two response attaining
that price, with weighted two-star distance exactly one and minimum
entry exactly \(b\). In particular, the minimum is attained.
\end{theorem}

\begin{proof}
The published floor-capacity theorem
\cite[Theorem~6.1, equations~(39)--(42)]{acap} gives the two parity
alternatives and eight clipped alternatives, together with exact gap,
floor and rational attainment. Its effective-tolerance substitution is
\(\eta=g\tau\). The clipped four terms become
\eqref{cap:clipped} directly: the published variables
\(J_{\mathrm{cl}},s_{\mathrm{cl}},\rho_{\mathrm{cl}}\) are
\(G_{\varepsilon k},r_{\varepsilon k},d_{\varepsilon k}\).
The equivalence of the published unclipped formula and
\eqref{cap:unclipped} is proved in
Appendix~\ref{bridge:section}. Minimizing the latter over the two
orientations gives \eqref{cap:merged-U}, since its three terms are
nonincreasing in the parity minimum. These substitutions prove
\eqref{cap:formula} without changing the published attainment statement.
\end{proof}

The theorem is an imported capacity result in equivalent notation;
the quantitative redistribution theorem below is a consequence of it.
Its network interpretation retains the published width-two recognition,
Sun synthesis and weighted-distance premises. In particular,
\(\mathcal T_2\) means two independent stars, not every possible
network with two hidden bits.

\subsection{Why an eligibility threshold causes no jump}

The clipped prices are present only on closed regions. One must check
what happens when a price disappears; continuity does not follow merely
because every individual expression is continuous.

\begin{lemma}[Continuity at the closed thresholds]\label{cap:continuity}
On positive effective tolerances and nonnegative floors,
\(\Phi(\eta,b)\) is continuous and has finitely many affine pieces.
For fixed \(\eta\), it is nondecreasing in \(b\).
At \(b=B_k^\varepsilon\),
\begin{equation}
  \mathsf U_\varepsilon(\eta,b)
               \le\mathsf C_{\varepsilon k}(\eta,b).             \label{cap:handoff}
\end{equation}
\end{lemma}

\begin{proof}
At that threshold, the clipped attainer of
\cite[Lemma~6.7]{acap} has \(v_k=b=B_k^\varepsilon\).
For \(j\in I_k\), its other high entries have the form
\[
 v_j=P-u_j+t_j,\qquad
 P=\sum_{i\in I_k}u_i,\qquad
 t_j=B_j^\varepsilon+
          \sum_{i\in I_k\setminus\{j\}}A_i^\varepsilon.
\]
The private low response costs satisfy \(u_i\ge b\), so
\(P-u_j\ge2b\ge0\), while \(t_j>B_j^\varepsilon\).
Thus every other high entry meets its unclipped threshold too.
The same response is feasible for this orientation's unclipped problem,
and its cost proves~\eqref{cap:handoff}.

Inside every region with a fixed set of eligible roots, the minimum
in \eqref{cap:formula} is a finite minimum of finite maxima of affine
functions. At a boundary, any departing clipped price is at least
an unclipped price that remains available. Its departure cannot change
the limiting minimum. This argument applies to all roots tied at the
same threshold, and also when tolerances vary. Thus the full value is
continuous and piecewise affine. Finally, increasing the floor shrinks
the feasible source set, so its minimum cost is nondecreasing.
\end{proof}

Later limiting arguments use the declared continuous scalar extension
of this value formula to nonnegative tolerances. Such a limit is a
statement about capacity values; it does not define a weighted distance
by dividing by zero tolerances. A raw requested gap of zero has the
separate elementary value \(8b\). For a positive raw gap \(g\), the
effective tolerance convention remains \(\eta=g\tau\).

% End of source fragment. Review/carry-forward provenance is in README.md
% and DEPENDENCIES.json, not in the mathematical exposition.

\section{A floor increase with a lower optimal total}
\label{ex:worked}

The following calculation shows both what is optimized and why the
tolerance allocation matters. In lexicographic order take
\[
\begin{aligned}
 \eta&=(2,14,4,2,4,2,2,2),& b&=12,\\
 \eta'&=(1,13,4,2,4,2,3,3),& b'&=13.
\end{aligned}
\]
Both tolerance totals are $32$. The displacement is
$h=(-1,-1,0,0,0,0,1,1)$, so $m(h)=2$ and
$\max_x|h_x|=1$. The claimed attaining responses are
\[
 F=(12,32,22,20,14,12,12,20),\qquad
 F'=(13,27,19,13,19,13,13,19).
\]
Their totals are $144$ and $136$. We verify minimality and feasibility
separately; evaluating one candidate upper price alone would not prove
minimality.

Use the paired tolerance indexing of Section~\ref{cap:section}. The
unclipped calculations in the two orientations are
\[
\begin{array}{c|c|c|c|c}
 &w&m&\text{three prices}&U\\\hline
 \eta,\text{ even low}&(4,6,6,16)&4&(144,136,128)&144\\
 \eta,\text{ odd low}&(0,10,10,12)&0&(160,152,128)&160\\
 \eta',\text{ even low}&(6,6,6,14)&6&(136,130,136)&136\\
 \eta',\text{ odd low}&(2,10,10,10)&2&(152,146,136)&152
\end{array}
\]
The odd-low row uses an equivalent simultaneous reordering of the four
complementary pairs. Its price is unaffected.

For a clipped high row $z$, eligibility requires $b\le\eta_z$.
Only $z=001$ qualifies at either endpoint; after the change it qualifies
exactly at equality. Its four prices are
\[
 (94,134,170,171)\quad\hbox{before},\qquad
 (104,136,178,181)\quad\hbox{after}.
\]
Thus its maxima are $171$ and $181$. All seven other clipped alternatives
are inadmissible, irrespective of their formal values. The complete
capacity formula therefore gives
\[
 \Phi(\eta,12)=\min(144,160,171)=144,\qquad
 \Phi(\eta',13)=\min(136,152,181)=136.
\]

To check the responses, write their low and high costs in complementary
pairs as $u_i,v_i$ and put $E=\sum u_i$, $O=\sum v_i$. Their data are
\[
\begin{array}{c|c|c|c|c}
 &u&v&(E,O)&(u_i+v_i)_{i=0}^3\\\hline
 F&(12,20,12,12)&(20,14,22,32)&(56,88)&(32,34,34,44)\\
 F'&(13,13,13,13)&(19,19,19,27)&(52,84)&(32,32,32,40)
\end{array}
\]
Both obey $u_i,v_i\ge0$, $E\le O\le2E$ and $u_i+v_i\le E$.
The imported strict-response center criterion\cite[Theorem~12.13]{compression}
requires some $k$ with
\[
 \sum_{j\ne k}\max(0,v_j-u_k,v_k-u_j)\le E-2u_k.
\]
At the low row $000$ the two comparisons are respectively
$2+10+20=32\le32$ and $6+6+14=26\le26$.
The following face calculation shows strictness, so the criterion gives
actual width-two source responses. It invokes the companion realization
theorem; no new primitive-network constructor is needed here.

For a pair $i<j$ with complementary indices $k,l$, the imported weighted
distance chart for such a strict response is
\[
 d_{ij}=\max\left\{0,
 \frac{v_i+v_j-u_k-u_l}{B_i+B_j+A_k+A_l},
 \frac{v_i-u_k-u_l}{B_i+A_k+A_l},
 \frac{v_j-u_k-u_l}{B_j+A_k+A_l}\right\},
 \qquad\Gamma_\eta(F)=\min_{i<j}d_{ij}.
\]
In pair order $01,02,03,12,13,23$, the six ordinary square numerators
are $(10,10,20,12,22,22)$ before and $(12,12,20,12,20,20)$ after.
They are positive and equal their respective weighted denominators.
Also every high cost satisfies $v_i\ge B_i$. Subtracting $v_j-B_j\ge0$
from the square equality proves that its shortened direction is at most
one, and the same holds with $i,j$ exchanged. Hence every complete chart
equals one: the weighted gap of each printed response is exactly one.
The floors are attained, completing the feasibility check.

The mechanism is visible in the prices. Reallocation raises the smallest
demand $m$ from $4$ to $6$, lowering $5T-4m$ by eight. The higher floor
activates another affine price, but it only ties the new value $136$.
Indeed, along the simultaneous interpolation
$\eta(t)=\eta+th$, $b(t)=12+t$, with rational $0\le t\le1$, the three even-low
prices are $144-8t$, $136-6t$ and $128+8t$.
The first is largest until the last endpoint. The odd-low alternative is
at least $160-8t$, and the eligible clipped alternative is at least
$171+10t$. Consequently $\Phi(\eta(t),b(t))=144-8t$ for these rational parameters. The same calculation holds for every real parameter in the scalar extension of the formula.
This is an explicit affine segment, not a claim that all finite changes
stay in one region. The example alone establishes no universal change
range for all profiles of total $32$.

% Context-aware mathematical authoring from the corrected retained core.
% Start: 2026-10-25 15:37:26 UTC. Source identities and limits: CHAPTER_README.md.
% Requires amsmath, amssymb, amsthm; theorem, lemma, proposition, remark.
% Input this main chapter before \appendix. After \appendix call
% \CommonFloorConstructionAppendix to print the construction calculations.

\section{Redistribution at a fixed numerical tolerance total}
\label{mod:section}

The total allowance available for approximation may be conserved even though
its distribution among boundary states changes.  Conservation alone still
allows one to rescale the initial specification.  Fixing the numerical total
removes that freedom.  The sharp change in the minimum source cost then has
several regimes, and its limiting values need not be attained by positive
tolerances.

Throughout this section, \(\Phi(\eta,b)\) is the minimum \emph{total}
boundary cost defined in the model, with requested weighted gap one from
\(\mathcal T_2\) and source class \(\mathcal W_2\).
The effective tolerance is \(\eta=g\tau\) when the originally requested
gap is \(g>0\).  The floor constrains all eight observable entries.
It is unchanged between the two specifications.

\subsection{The sharp modulus and its attainment}
\label{mod:statement}

For \(T\in\mathbb Q_{>0}\) and \(a\in\mathbb Q_{\ge0}\), let \(\mathcal D_T(a)\) be the set of
numbers
\[
 \Phi(\eta',b)-\Phi(\eta,b)
\]
obtained from
\[
 \eta,\eta'\in\mathbb Q_{>0}^{8},\qquad
 \sum_v\eta_v=\sum_v\eta'_v=T,\qquad
 b\in\mathbb Q_{\ge0},\qquad
 \frac12\sum_v|\eta'_v-\eta_v|\le a.
\]
The last quantity is the \emph{moved mass}.  Because the coordinate sum is
unchanged, it equals both the total decrease and the total increase in the
tolerance coordinates.

\begin{theorem}[Sharp fixed-total redistribution]
\label{mod:theorem}
For \(T\in\mathbb Q_{>0}\) and \(a\in\mathbb Q_{\ge0}\),
\begin{equation}
 \sup_{d\in\mathcal D_T(a)}|d|=M_T(a),\qquad
 M_T(a)=
 \begin{cases}
 7a,&0\le a\le T/2,\\
 (14T+7a)/5,&T/2\le a\le17T/24,\\
 (32T+3a)/9,&17T/24\le a\le11T/15,\\
 (58T+9a)/17,&11T/15\le a\le7T/8,\\
 31T/8,&a\ge7T/8.
 \end{cases}
 \label{mod:modulus}
\end{equation}
The complete rational change set is
\begin{equation}
 \mathcal D_T(a)=
 \begin{cases}
 [-7a,7a]\cap\mathbb Q,&0\le a<T/2,\\
 (-M_T(a),M_T(a))\cap\mathbb Q,&a\ge T/2.
 \end{cases}
 \label{mod:range}
\end{equation}
Every value in these sets is attained already at floor zero.  In the
continuous nonnegative scalar completion, the two boundary values are also
attained at floor zero.
\end{theorem}

The supremum in this statement ranges over all \emph{unchanged common
floors} \(b\).  It gives a uniform bound at every such floor; it does not
assert the same exact supremum at every individually prescribed positive
floor.  There is no additional active coordinate-change constraint.
If one imposes \(\max_v|\eta'_v-\eta_v|\le B\) with \(B\ge a\), the
constraint is redundant, since each coordinate change is at most the moved
mass.  A cap on the tolerance coordinates themselves would be a different
restriction.

\paragraph{Proof roadmap.}
A direct coefficient estimate gives the first bound \(7a\).
For larger movement, the largest tolerance coordinate becomes informative.
We first bound the zero-floor capacity in terms of that coordinate.
Next we subtract the unavoidable floor contribution \(8b\) and show how
the remaining cost can change as the common floor rises.  If the initial
vector has largest coordinate \(T-s\), its residual cost is bounded below
in terms of \(s\); movement of at most \(a\) leaves a final coordinate
at least \(T-s-a\).  Comparing these two bounds gives the three middle
lines in~\eqref{mod:modulus}.  Explicit families prove sharpness.  They
also explain why the first regime has positive extremizers while the later
ones require a limit with zero coordinates.

\subsection{A compact formula and the elementary movement bound}
\label{mod:catalogue-reminder}

We use the compact capacity law of Theorem~\ref{cap:compact-theorem},
which is linked there to the published eight-scale floor law
\cite[Theorem~6.1, equations~(39)--(42)]{acap}.
Here is the notation needed for the proof.  Pair each even row with its
bitwise complement:
\begin{equation}
 (A_0,A_1,A_2,A_3)=(\eta_{000},\eta_{011},\eta_{101},\eta_{110}),
 \quad
 (B_0,B_1,B_2,B_3)=(\eta_{111},\eta_{100},\eta_{010},\eta_{001}).
 \label{commonfloor:paired-tolerances}
\end{equation}
Both orientations \((A,B)\) and \((B,A)\) are included.
Put
\[
 E=\sum_iA_i,\qquad
 w_i=B_i+E/2-A_i,\qquad \mu=\min_iw_i.
\]
The unclipped price in this orientation is
\begin{equation}
 \mathsf U=
 \max\{5T-4\mu,\ 4(T-\mu)+2b,\ T+(-\mu)_++8b\}.
 \label{commonfloor:unclipped}
\end{equation}
For a root \(k\), let \(I=\{0,1,2,3\}\setminus\{k\}\), and set
\[
 p=\sum_{i\in I}A_i,\qquad J_i=B_i+p-A_i,\qquad
 G=\sum_{i\in I}J_i,\qquad
 u=G-\min_{i\in I}J_i,\qquad \theta=p-A_k.
\]
Its clipped price is
\begin{equation}
 \mathsf C_k=
 \max\{5G-7\theta+b,\ G+4u-3\theta+5b,\
              G+u+11b,\ (3G+23b)/2\}.
 \label{commonfloor:clipped}
\end{equation}
This price is admissible exactly when \(b\le B_k\), including equality.
The capacity is the minimum of the two always-admissible prices
\(\mathsf U\) and all admissible clipped prices.
Simultaneously permuting the four paired indices leaves this scalar
catalogue unchanged.  This algebraic symmetry is all that is needed below.

Table~\ref{red:notation-key} translates these local parameters into the
notation of Sections~\ref{cap:section} and~\ref{red:section}.
Lemma~\ref{cap:continuity} proves continuity across all admissibility
thresholds and a finite affine decomposition with rational coefficients.
We use that result in the movement argument below.

\begin{lemma}[A uniform movement bound]
\label{mod:small-bound}
For positive rational \(\eta,\eta'\) of the same total, at every common
rational floor \(b\ge0\),
\[
 |\Phi(\eta',b)-\Phi(\eta,b)|
 \le\frac72\sum_v|\eta'_v-\eta_v|.
\]
\end{lemma}
\begin{proof}
Expanding~\eqref{commonfloor:unclipped}--\eqref{commonfloor:clipped}
shows that every affine expression has a coefficient between zero and
seven at each tolerance coordinate.  The patterns are displayed in Table~\ref{mod:coefficient-table};
\(r\ne k\) denotes a selected private index.
\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
Expression & \(A\)-coefficients & \(B\)-coefficients \\ \hline
\(5T-4w_k\) & \(7\) at \(k\); \(3\) otherwise
                & \(1\) at \(k\); \(5\) otherwise \\
\(4T-4w_k+2b\) & \(6\) at \(k\); \(2\) otherwise
                & \(0\) at \(k\); \(4\) otherwise \\
\(T-w_k+8b\) & \(3/2\) at \(k\); \(1/2\) otherwise
                & \(0\) at \(k\); \(1\) otherwise \\
\(T+8b\) & all \(1\) & all \(1\) \\
first clipped line & \(7\) at \(k\); \(3\) otherwise
                & \(0\) at \(k\); \(5\) otherwise \\
second, selected at \(r\) & \(7\) at \(r\); \(3\) otherwise
                & \(0\) at \(k\), \(1\) at \(r\); \(5\) otherwise \\
third, selected at \(r\) & \(0\) at \(k\), \(4\) at \(r\); \(3\) otherwise
                & \(0\) at \(k\), \(1\) at \(r\); \(2\) otherwise \\
fourth clipped line & \(0\) at \(k\); \(3\) otherwise
                & \(0\) at \(k\); \(3/2\) otherwise
\end{tabular}
\caption{Tolerance-coordinate coefficients in the compact capacity
catalogue. Table~\ref{red:pattern-table} gives the same patterns in
Section~\ref{red:section}'s notation and includes the floor coefficients.}
\label{mod:coefficient-table}
\end{table}
For example, the third clipped line is
\(\max_{r\in I}(2G-J_r)+11b\), giving the indicated coefficients.
We need only that every occurring pattern is in this table, not that
every listed pattern is active somewhere.

Write \(h=\eta'-\eta\) and \(m=\frac12\sum_v|h_v|\).
Since \(\sum_vh_v=0\), the positive and negative coordinate masses of
\(h\) are both \(m\).  Therefore any vector \(c\) with
\(0\le c_v\le7\) satisfies \(-7m\le c\cdot h\le7m\).
Along \(\eta+t h\), \(0\le t\le1\), the floor stays fixed and all
tolerances remain positive.  Continuity and the finite selector list
partition this segment into finitely many affine pieces.  Each slope is
\(c\cdot h\) for one of the displayed patterns.  Integrating the slopes
proves the claim.  Equivalently, this argument may be performed in the
continuous scalar extension between the rational endpoints; it makes no
additional claim about real network representations.
\end{proof}

\subsection{Two bounds controlled by the largest coordinate}
\label{mod:coordinate-bounds}

At floor zero every clipped root is admissible, and the catalogue becomes
particularly simple.  Put
\[
 O=\sum_iB_i,\quad H=3E+5O,\quad H'=5E+3O,\quad
 d_* =\max_i(A_i-B_i),\quad n_* =\max_i(B_i-A_i).
\]

\begin{lemma}[The exact zero-floor prices]
\label{mod:zero-floor}
On the nonnegative simplex of total \(T>0\), the continuous scalar
extension satisfies
\begin{align}
 \mathsf c_k&=H-5B_k+4\max(A_k,d_*),\nonumber\\
 \mathsf c'_k&=H'-5A_k+4\max(B_k,n_*),\nonumber\\
 \Phi(\eta,0)&=\min_k\{\mathsf c_k,\mathsf c'_k\}.
 \label{mod:root-prices}
\end{align}
\end{lemma}
\begin{proof}
For one root write
\[
 \alpha=A_k,\quad z=B_k,\quad
 X=\sum_{i\ne k}A_i,\quad Y=\sum_{i\ne k}B_i,\quad
 \delta_* =\max_{i\ne k}(A_i-B_i).
\]
Its four zero-floor clipped lines are
\[
 \begin{aligned}
 \mathsf p&=5Y+3X+7\alpha,&
 \mathsf q&=5Y+3X+3\alpha+4\delta_*,\\
 \mathsf r&=2Y+3X+\delta_*,&
 \mathsf v&=3Y/2+3X.
 \end{aligned}
\]
Here \(\mathsf p-\mathsf v=7Y/2+7\alpha\ge0\).
Also \(\delta_*\ge-Y\), so
\(\mathsf q-\mathsf r=3(Y+\alpha+\delta_*)\ge0\).
The clipped maximum is therefore \(\max(\mathsf p,\mathsf q)\).
Inserting the selected difference \(A_k-B_k\) in the private maximum
does not change \(\max(A_k,\delta_*)\), since \(A_k-B_k\le A_k\).
This gives the first formula, and exchanging the two arrays gives the
second.

Since \(\mu\le T/4\) and \(\mu\ge-T/2\), the first line of
\eqref{commonfloor:unclipped} dominates at floor zero.
Choose \(k\) maximizing \(A_k-B_k\).  Then
\(\mathsf c_k=\mathsf U-B_k\le\mathsf U\).
The same argument in the other orientation removes its unclipped price.
Thus the minimum of the eight prices gives the whole capacity.
All formulas remain valid with zero coordinates, and define the claimed
continuous scalar extension.  No weighted norm with a zero denominator
is being defined.
\end{proof}

Let \(M=\max_v\eta_v\).  Reorient and permute the pairs so that
\(B_0=q=M\).  Define the convenient upper prices
\begin{equation}
 \mathsf j_i=H'-5A_i+4q.
 \label{mod:upper-prices}
\end{equation}
Because \(B_i\le q\) and \(n_*\le q\), we have
\(\Phi(\eta,0)\le\mathsf c'_i\le\mathsf j_i\).
Consequently any convex average of prices \(\mathsf c_k\) and
\(\mathsf j_i\) is also an upper bound for \(\Phi\).
This simple averaging observation will eliminate the remaining coordinates
from the estimates.

\begin{lemma}[First largest-coordinate bound]
\label{mod:first-envelope}
For nonnegative tolerances of total \(T>0\),
\begin{equation}
 \Phi(\eta,0)\le R_T(M):=\frac{21T-7M}{5}.
 \label{mod:R-bound}
\end{equation}
\end{lemma}
\begin{proof}
If \(d_*\le A_0\), then \(\mathsf c_0=H-5q+4A_0\), and
\[
 3\mathsf c_0+2\mathsf j_0=21T-7q-2(E-A_0).
\]
If \(d_*>A_0\), choose \(i\) attaining \(d_*\).  Then
\(\mathsf c_0=H-5q+4A_i-4B_i\), and
\[
 3\mathsf c_0+2\mathsf j_i
       =21T-7q-2(E-A_i)-12B_i.
\]
The remainders in both identities are nonnegative.
Average the two prices with weights \(3/5\) and \(2/5\).
\end{proof}

\begin{lemma}[Complementary two-line bound]
\label{mod:two-line-envelope}
For nonnegative tolerances of total \(T>0\),
\begin{equation}
 \Phi(\eta,0)\le Q_T(M):=
 \max\left\{\frac{67T-9M}{17},\frac{35T-3M}{9}\right\}.
 \label{mod:Q-bound}
\end{equation}
\end{lemma}
\begin{proof}
Write \(Q_2=(67T-9q)/17\) and \(Q_3=(35T-3q)/9\).
We distinguish three exhaustive cases.

\emph{Case 1: \(A_0\le d_*\).}
Choose \(i\) attaining \(d_*\).  As
\(A_0-B_0=A_0-q<A_0\), we have \(i\ne0\).
Then
\[
 \Phi(\eta,0)\le\frac{5\mathsf c_0+4\mathsf j_i}{9}
   =\frac{35T+2O-9q-20B_i}{9}\le Q_3.
\]
For the last inequality, let \(j,l\) be the two indices outside
\(\{0,i\}\).  Subtracting the middle numerator from \(9Q_3\) gives
\[
 2(q-B_j)+2(q-B_l)+18B_i\ge0.
\]

\emph{Case 2: \(d_*\le\min_iA_i\).}
Every \(\mathsf c_k\) uses its \(A_k\) branch.  Expansion gives
\[
 7\mathsf c_0+2(\mathsf c_1+\mathsf c_2+\mathsf c_3)
             +4\mathsf j_0=67T-9q.
\]
The nonnegative weights sum to seventeen; hence \(\Phi\le Q_2\).

\emph{Case 3: \(A_0>d_*>\min_iA_i\).}
Here \(d_*>0\), while \(A_0-B_0=A_0-q\le0\) because \(q\) is a
largest tolerance. Hence every maximizing index is private. Relabel one as 1
and write
\[
 A=(\alpha,u,w,r),\qquad B=(q,v,z,s),\qquad d_*=u-v>0.
\]
The five prices used below are
\[
 \begin{aligned}
 \mathsf c_0&=H+4\alpha-5q,\\
 \mathsf j_0&=H'-5\alpha+4q,\qquad
 \mathsf j_1=H'-5u+4q,\\
 \mathsf c_2&=H-5z+4\max(w,d_*),\\
 \mathsf c_3&=H-5s+4\max(r,d_*).
 \end{aligned}
\]
There are four possibilities for the last two maxima.
Call selection of the private coordinate \(w\) or \(r\) a P choice,
and selection of \(d_*\) a Q choice.

For PP, QP and PQ put
\[
 V_0=\frac{95\mathsf c_0+68\mathsf j_0+2\mathsf j_1
                       +10\mathsf c_2+10\mathsf c_3}{185},
 \qquad L_4=\frac{147T-29q}{37}.
\]
These are convex weights.  Direct expansion gives
\[
 185(L_4-V_0)=
 \begin{cases}
 50d_*,&\text{PP},\\
 10d_*+40w,&\text{QP},\\
 10d_*+40r,&\text{PQ}.
 \end{cases}
\]
Thus \(\Phi\le V_0\le L_4\).  Furthermore,
\[
 Q_2-L_4=\frac{20(8q-T)}{629}\ge0,
\]
since \(q\) is a largest coordinate of an eight-vector of total \(T\).
These three subcases give \(\Phi\le Q_2\).

For QQ use
\[
 V_1=\frac{105\mathsf c_0+84\mathsf j_0+16\mathsf j_1
                       +10\mathsf c_2+10\mathsf c_3}{225}.
\]
The weights again sum to their denominator, and
\[
 225(Q_3-V_1)=30v\ge0.
\]
Hence \(\Phi\le Q_3\).  This proves the third case.
Every tolerance vector belongs to at least one main case, and each of the
two remaining binary maxima has been covered.  Ties may be assigned to
either neighboring case.
\end{proof}

\begin{lemma}[The zero-floor envelope]
\label{mod:envelope}
On \(T/8\le M\le T/2\),
\begin{equation}
 \Phi(\eta,0)\le P_T(M):=
 \begin{cases}
 (67T-9M)/17,&T/8\le M\le4T/15,\\
 (35T-3M)/9,&4T/15\le M\le7T/24,\\
 (21T-7M)/5,&7T/24\le M\le T/2.
 \end{cases}
 \label{mod:P-envelope}
\end{equation}
Extend \(P_T\) constantly as \(31T/8\) below \(T/8\).
The resulting function is nonincreasing and has slope magnitude at most
\(7/5\) on \(( -\infty,T/2]\).
\end{lemma}
\begin{proof}
Combine~\eqref{mod:R-bound} and~\eqref{mod:Q-bound}.
The two lines defining \(Q_T\) meet at \(M=4T/15\).
Its second line meets \(R_T\) at \(M=7T/24\).
On the indicated intervals, their smaller upper bound is exactly
\eqref{mod:P-envelope}.  At \(M=T/8\) it equals \(31T/8\).
The slopes of its three pieces are \(-9/17\), \(-1/3\) and \(-7/5\),
which prove the last assertion and continuity at the joins.
\end{proof}

\subsection{How the common floor enters the bound}
\label{mod:floor-section}

Subtract the unavoidable sum of the eight entry floors:
\begin{equation}
 S(\eta,b)=\Phi(\eta,b)-8b.
 \label{mod:residual-definition}
\end{equation}
This is a scalar residual; it is not assumed to be invariant under adding
constants to a fixed response.  Its usefulness is that a common floor
cancels from the change:
\(\Phi(\eta',b)-\Phi(\eta,b)=S(\eta',b)-S(\eta,b)\).

\begin{lemma}[Residual bounds at every floor]
\label{mod:floor-reduction}
Let \(\eta\) be nonnegative of total \(T>0\), \(M=\max_v\eta_v\),
and \(s=T-M\).  Then
\begin{align}
 S(\eta,b)&\ge\min\{T,7s/3\},\label{mod:starting-deficit}\\
 M\le T/2\quad&\Longrightarrow\quad
 S(\eta,b)\le\max\{\Phi(\eta,0)-3b,7T/2\},
 \label{mod:small-max-floor}\\
 M\ge T/2\quad&\Longrightarrow\quad
 S(\eta,b)\le7T/2.\label{mod:large-max-floor}
\end{align}
In particular, for positive \(\eta\),
\begin{equation}
 0<S(\eta,b)\le31T/8.
 \label{mod:global-residual}
\end{equation}
Here statements on nonnegative vectors refer to the scalar catalogue,
not to a weighted distance with zero scales.
\end{lemma}
\begin{proof}
At a clipped root use the local notation \(\alpha,z,X,Y,\delta_*\)
from the proof of Lemma~\ref{mod:zero-floor}.  Subtracting \(8b\) from
its four lines gives
\begin{equation}
 \begin{aligned}
 \mathsf p(b)&=5Y+3X+7\alpha-7b,&
 \mathsf q(b)&=5Y+3X+3\alpha+4\delta_*-3b,\\
 \mathsf r(b)&=2Y+3X+\delta_*+3b,&
 \mathsf v(b)&=3Y/2+3X+7b/2,
 \end{aligned}
 \label{mod:residual-lines}
\end{equation}
valid while \(b\le z\).
The two decreasing lines and the two rising lines will play different
roles.

First,
\[
 \frac{\mathsf p(b)+2\mathsf v(b)}3
 =\frac{8Y+9X+7\alpha}{3}
 \ge\frac73(Y+X+\alpha)
 =\frac73(T-z)\ge\frac73s.
\]
Every clipped maximum is therefore at least \(7s/3\).
Every unclipped residual is at least \(T\), by its last line
\(T+(-\mu)_+\).  Taking the minimum over all admissible candidates proves
\eqref{mod:starting-deficit}.  If \(\eta\) is positive, \(s>0\), so the
residual is positive.

Suppose now that \(M\le T/2\).  Since \(b\le z\) and
\(\delta_*\le\max_{i\ne k}A_i\le M\), the rising lines obey
\[
 \mathsf r(b)\le3T-Y-3\alpha+\delta_*\le3T+M,
 \qquad
 \mathsf v(b)\le3T+z/2-3\alpha-3Y/2\le3T+M/2.
\]
Both are at most \(7T/2\).  The other two lines fall at rates seven and
three.  Choose a candidate attaining \(\Phi(\eta,0)\).
If it is unclipped, its first two residual lines fall at rates eight and
six, and its constant line is at most \(3T/2\), since \(\mu\ge-T/2\).
It gives~\eqref{mod:small-max-floor} at every floor.

If the chosen candidate is clipped at \(z\), the same conclusion follows
from the preceding bounds while \(b\le z\).  Beyond that threshold use
the same-orientation unclipped price.  To check the transition, put
\(d_{\rm all}=\max(\alpha-z,\delta_*)\).  Then
\(\mu=(\alpha+X)/2-d_{\rm all}\).  At \(b=z\) its first residual line
is exactly
\[
 5T-4\mu-8z=\max\{\mathsf p(z),\mathsf q(z)\}.
\]
Its second is this expression minus \(T\) plus \(2z\), hence no larger
because \(z\le M\le T/2\).  Its third is at most \(3T/2\).
The first two continue to fall at rates at least three.  This proves
\eqref{mod:small-max-floor}, including the threshold itself, without
assuming a favorable jump in a disappearing candidate.

Finally suppose \(M\ge T/2\).  Choose the orientation and root with
\(z=M\), so \(s=\alpha+X+Y\).  For \(b\le M\), using
\(\delta_*\le X\),
\[
 \begin{aligned}
 \mathsf p(b)&\le7s\le7T/2,&
 \mathsf q(b)&\le7s\le7T/2,\\
 \mathsf r(b)&\le4s+3M=4T-M\le7T/2,&
 \mathsf v(b)&\le3s+7M/2=3T+M/2\le7T/2.
 \end{aligned}
\]
For \(b\ge M\), use the better of the two unclipped prices.  If
\(\mu_*\) is the larger of their \(\mu\) values, each orientation gives
\(\mu\ge E/2-M\).  The larger of the two array totals is at least
\(T/2\), so \(\mu_*\ge T/4-M\).  The three residual lines of the
merged unclipped price are at most
\[
 \begin{aligned}
 4T+4M-8b&\le2T,\\
 3T+4M-6b&\le2T,\\
 T+\max(M-T/4,0)&\le7T/4.
 \end{aligned}
\]
This proves~\eqref{mod:large-max-floor}, including \(M=T/2\) and
\(b=M\).  Combining these floor bounds with
Lemma~\ref{mod:envelope} gives the upper bound in
\eqref{mod:global-residual}; positivity was proved first.
\end{proof}

\subsection{The universal upper bound}
\label{mod:upper}

We now connect movement to the one-vector estimates.  Let \(M,M'\) be
the largest coordinates before and after redistribution.  Set
\(s=T-M\), and write \(S,S'\) for the two residuals.  No single
coordinate can decrease by more than the moved mass.  Applying this to an
initial maximum gives
\begin{equation}
 M'\ge M-a=T-s-a.
 \label{mod:movement-maximum}
\end{equation}
For \(0\le a\le T/2\), Lemma~\ref{mod:small-bound} proves the required
upper bound.  Consider \(T/2\le a\le7T/8\), and put \(D=S'-S\).
We show the strict bound \(D<M_T(a)\).

If \(S'\le7T/2\), positivity of \(S\) gives
\(D<7T/2\le M_T(a)\).  If \(S\ge T\), then
\[
 D\le31T/8-T=23T/8<M_T(a).
\]
It remains to consider \(S'>7T/2\) and \(S<T\).
Equation~\eqref{mod:large-max-floor} forces \(M'<T/2\).
Equation~\eqref{mod:starting-deficit} and \(S<T\) force
\(S\ge7s/3\).  At the ending vector,
\eqref{mod:small-max-floor} now yields
\[
 S'\le\Phi(\eta',0)-3b\le P_T(M')-3b,
\]
because its other alternative \(7T/2\) is too small.  Therefore
\begin{align}
 D&\le P_T(M')-3b-7s/3\nonumber\\
  &\le P_T(T-a)+(7/5)s-3b-7s/3\nonumber\\
  &=P_T(T-a)-14s/15-3b
   <P_T(T-a).\label{mod:movement-remainder}
\end{align}
For the second step use~\eqref{mod:movement-maximum}, monotonicity and
the \(7/5\) slope bound of Lemma~\ref{mod:envelope}.
If \(T-s-a<T/8\), use the constant extension of \(P_T\).
This is only a scalar comparison; an actual largest coordinate is always
at least \(T/8\).

Substitution of \(M=T-a\) in~\eqref{mod:P-envelope} gives exactly the
three middle lines in~\eqref{mod:modulus}.  The coordinate transitions
\(7T/24\) and \(4T/15\) become the movement transitions
\(17T/24\) and \(11T/15\).  The four join values are
\begin{equation}
 M_T(T/2)=7T/2,\quad
 M_T(17T/24)=91T/24,\quad
 M_T(11T/15)=19T/5,\quad
 M_T(7T/8)=31T/8.
 \label{mod:joins}
\end{equation}
Exchanging the endpoints proves \(-M_T(a)<D\) as well.
For \(a\ge7T/8\), the global residual bound and positivity immediately
give \(|D|<31T/8\).  Thus every upper bound and every asserted strict
inequality from half-total movement onward has been proved.

\subsection{Sharpness and the role of positivity}
\label{mod:sharpness}

The limiting extremizers have a simple interpretation.  Initially almost
all tolerance is concentrated at one state, where the capacity approaches
zero.  The ending tolerance allocation spreads the mass so that several
root prices are equal.  Different equalities become restrictive as the
permitted movement increases; these produce the three middle lines.

First work on the nonnegative completion at total one and floor zero.
Take the initial vector to be the point mass \(B_0=1\).  Its capacity is
zero by~\eqref{mod:root-prices}.  If the ending value of \(B_0\) is
\(q\), the moved mass is \(1-q\).

\begin{lemma}[Limiting equality families]
\label{mod:limiting-families}
Let \(x=a/T\), and write \(q=1-x\).
The following total-one ending vectors have moved mass \(x\) from the
point mass and the indicated exact zero-floor capacities:
\begin{equation}
 \begin{aligned}
 A&=(0,\alpha,0,0),\qquad B=(q,0,r,r),\\
 \alpha&=(7-9x)/5,\qquad r=(14x-7)/10,
 \end{aligned}
 \label{mod:family-one}
\end{equation}
for \(1/2\le x\le17/24\), with capacity \((14+7x)/5\);
\begin{equation}
 A=(0,\alpha,t,t),\quad B=(q,0,q,q),\quad
 \alpha=(3x-1)/9,\quad t=(24x-17)/18,
 \label{mod:family-two}
\end{equation}
for \(17/24\le x\le11/15\), with capacity \((32+3x)/9\); and
\begin{equation}
 \begin{aligned}
 A&=(\alpha,t,t,t),\quad B=(q,u,u,u),\\
 \alpha&=(3-x)/17,\quad t=(37x-26)/51,\quad u=(23-19x)/51,
 \end{aligned}
 \label{mod:family-three}
\end{equation}
for \(11/15\le x\le7/8\), with capacity \((58+9x)/17\).
At \(x=7/8\) the ending vector is uniform and its capacity is \(31/8\).
\end{lemma}
\begin{proof}
Each displayed vector is nonnegative and sums to one.  In the first family
\(q\ge r\ge0\) and \(q\ge\alpha\ge0\); in the second,
\(q\ge\alpha\ge t\ge0\).  Inserting the arrays in the eight exact
prices~\eqref{mod:root-prices} gives their stated minima.
The full price tables and nonnegative remainders are in
Appendix~\ref{mod:construction-appendix}; those calculations cover all
candidates, rather than only a selected upper witness.
For the third family put \(r=u-t=7(7-8x)/51\ge0\).
The identities
\[
 q-\alpha=6r/7,\qquad q-u=4r/7,\qquad q-t=11r/7
\]
fix all branches of the maxima in~\eqref{mod:root-prices}.
The four resulting price types have differences \(0,0,0\) and
\(3(7-8x)/17\) from the proposed value.  This proves the claim.
\end{proof}

For \(a\ge7T/8\), reuse the point-mass-to-uniform pair after scaling
by \(T\); it moves only \(7T/8\), so it is within budget.
For any of these completion pairs mix both endpoints with the same
positive uniform vector \(u_T=(T/8,\ldots,T/8)\):
\begin{equation}
 \eta_\varepsilon=(1-\varepsilon)\eta+\varepsilon u_T,
 \qquad
 \eta'_\varepsilon=(1-\varepsilon)\eta'+\varepsilon u_T,
 \quad 0<\varepsilon<1.
 \label{mod:uniform-mixing}
\end{equation}
Rational \(\varepsilon\) gives positive rational vectors of exact total
\(T\).  Movement is multiplied by \(1-\varepsilon\), hence remains
within budget.  The zero-floor expression~\eqref{mod:root-prices} is
continuous, so the changes tend to \(M_T(a)\).  The upper-bound argument
already excluded equality for \emph{every} positive pair when
\(a\ge T/2\); nonattainment is not being inferred merely from the zero
coordinates in these particular families.

For smaller movement there are genuine positive extremizers.

\begin{lemma}[Positive equality below half the total]
\label{mod:small-attainers}
If \(0\le a<T/2\), choose rational
\(0<\varepsilon<(T-2a)/8\).  Let the initial tolerance at 111 be
\(T-7\varepsilon\) and all other tolerances be \(\varepsilon\).
Moving \(a\) units from 111 to 000, at floor zero, changes the capacity
by exactly \(7a\).
\end{lemma}
\begin{proof}
For a transfer \(h\in[0,a]\), the paired arrays are
\[
 A=(\varepsilon+h,\varepsilon,\varepsilon,\varepsilon),\qquad
 B=(T-7\varepsilon-h,\varepsilon,\varepsilon,\varepsilon).
\]
They are positive and have total \(T\).
The selected root has four prices
\[
 31\varepsilon+7h,\quad27\varepsilon+3h,\quad
 15\varepsilon,\quad27\varepsilon/2.
\]
The first is their maximum.  The other seven root candidates are no
smaller, as their first-line comparisons in
Appendix~\ref{mod:construction-appendix} show.  Thus
\begin{equation}
 \Phi(\eta(h),0)=31\varepsilon+7h.
 \label{mod:epsilon-family-value}
\end{equation}
The change from \(h=0\) to \(h=a\) is \(7a\), with moved mass exactly
\(a\).  Reversal gives \(-7a\).
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{mod:theorem}]
The upper bounds were proved in Section~\ref{mod:upper}.
Lemma~\ref{mod:limiting-families} and the mixing
\eqref{mod:uniform-mixing} prove sharpness of every bound from
\(a=T/2\) onward, while Lemma~\ref{mod:small-attainers} gives actual
equality below it.  The constant part uses the uniform endpoint, as
explained above.  This proves~\eqref{mod:modulus} and all boundary
attainment assertions.

For the complete rational range below \(T/2\), use the same positive
construction with each rational \(h\in[0,a]\) in
\eqref{mod:epsilon-family-value}, then reverse endpoints.
For \(a\ge T/2\), fix rational \(0<d<M_T(a)\).
Choose a rational positive mixture with capacity change greater than
\(d\).  Hold its initial vector fixed and interpolate the ending vector
from the initial vector to the constructed endpoint.  Positivity, total
and the movement constraint persist.  The capacity difference starts at
zero and ends above \(d\).  Along this rational segment,
\eqref{mod:root-prices} is continuous with finitely many rational affine
pieces.  One of them therefore takes the value \(d\) at a rational
parameter.  Reversal gives negative values; identical endpoints give
zero.  Together with the strict upper and lower bounds this proves
\eqref{mod:range}.
\end{proof}

The proof uses the imported exact capacity law, but no finite linear-program
cover, graph census or list of attained parameter chambers.  Every auxiliary
inequality used for the modulus has been proved above.  This does not remove
the classification, distance and realization premises of the imported
capacity law.  Nor does the theorem describe the motion of one selected
physical network: it compares the optima of two source-design problems.

% Deferred appendix: invoke after the integrating manuscript's \appendix.
\newcommand{\CommonFloorConstructionAppendix}{%
\section{Complete price comparisons for the fixed-total families}
\label{mod:construction-appendix}

This appendix records the remaining substitutions used in the sharpness
proof.  In every case the prices are those of
Lemma~\ref{mod:zero-floor}, which already removed the unclipped candidates
at floor zero.  Thus checking all eight prices proves an exact capacity,
not merely an upper bound.

\subsection{The first two limiting families}
For~\eqref{mod:family-one} put \(L=(14+7x)/5\).
The root prices, in index order 0,1,2,3, are
\[
\begin{array}{c|cccc}
\text{orientation}&0&1&2&3\\ \hline
(A,B)&L&L+5q&L+5(q-r)&L+5(q-r)\\
(B,A)&L+5\alpha&L&L+5\alpha&L+5\alpha
\end{array}
\]
All differences from \(L\) are nonnegative, because
\(q\ge r\ge0\) and \(\alpha\ge0\) throughout the stated interval.
The entries total one since \(\alpha+q+2r=1\).

For~\eqref{mod:family-two} put \(K=(32+3x)/9\).
The entries total one since \(\alpha+2t+3q=1\), and the complete table is
\[
\begin{array}{c|cccc}
\text{orientation}&0&1&2&3\\ \hline
(A,B)&K&K+5q&K&K\\
(B,A)&K+5\alpha&K&K+5(\alpha-t)&K+5(\alpha-t)
\end{array}
\]
Here \(q\ge\alpha\ge t\ge0\).  For example, the selected root in the
first orientation gives
\(10q+7\alpha+6t=K\), while the opposite selected root gives
\(13q+10t=K\).  Thus both tables have exactly the stated minimum.

\subsection{The third limiting family}
For~\eqref{mod:family-three}, let \(L=(58+9x)/17\).
The entries total one:
\(\alpha+3t+q+3u=1\).  The branch relations printed in the main proof
show that the four root types have the following prices:
\[
\begin{array}{c|c|c}
\text{root type}&\text{price}&\text{difference from }L\\ \hline
 B_0&7\alpha+9t+15u&0\\
 \text{private }B&3\alpha+13t+5q+10u&0\\
 \text{opposite }A_0&7q+9u+15t&0\\
 \text{opposite private }A&3q+13u+5\alpha+10t&3(7-8x)/17
\end{array}
\]
Their multiplicities are 1,3,1,3.  In particular all eight prices are at
least \(L\), with equality present.  At \(x=7/8\), every coordinate is
\(1/8\) and the capacity is \(31/8\).

\subsection{The positive small-movement family}
Use the notation of Lemma~\ref{mod:small-attainers}, and write
\(V=31\varepsilon+7h\).  The selected root has its exact price \(V\).
The complementary root has first line
\[
 7T-25\varepsilon-7h.
\]
Its difference from \(V\) is nonnegative precisely when
\(h\le T/2-4\varepsilon\), as assumed.
The remaining first-line prices occur in triples:
\[
 5T-9\varepsilon-2h,\qquad3T+7\varepsilon+2h.
\]
Their differences from \(V\) are
\[
 5T-40\varepsilon-9h,\qquad3T-24\varepsilon-5h,
\]
and each is at least \(T/2-4\varepsilon>0\) when
\(h\le T/2-4\varepsilon\).  All eight clipped candidates are covered.

For an additional check against the original catalogue, the larger of the
two adjusted minima is
\(\mu_*=2\varepsilon+h/2\).  Indeed the first orientation has this
value at three roots and has fourth value
\(T-6\varepsilon-3h/2\); the second orientation has minimum
\(6\varepsilon-T/2+3h/2\).  The assumed bound on \(h\) gives both
comparisons.  The merged unclipped price is
\(5T-8\varepsilon-2h\), whose difference from \(V\) is
\[
 5T-39\varepsilon-9h\ge T/2-3\varepsilon>0.
\]
Consequently the full catalogue, including its two unclipped alternatives,
has value \(V\).  This completes the elementary checks used in the
positive equality construction.
}% end \CommonFloorConstructionAppendix

% Integrated-paper chapter. Requires amsmath, amssymb, amsthm, booktabs.
% All theorem/equation labels in this contribution have the prefix red:.
\section{Redistribution when the common total is not prescribed}
\label{red:section}

The preceding fixed-total modulus asks what can happen when a numerical
tolerance total $T$ is specified in advance.  We now ask a different question.
The total must be conserved during each comparison, but its numerical value
may be chosen with the starting specification.  This freedom permits a sharp
law for simultaneous bounds on the amount moved, the largest coordinate
change, and a prescribed change of the observable floor.

The proof has three steps.  First, the capacity formula restricts its affine
gradients to eight simple coefficient patterns.  Second, a conserved transfer
is most effective when it moves mass from the smallest coefficients to the
largest.  Finally, five explicit open regions of the capacity formula supply
positive rational instances attaining the resulting bounds.  The last step
is essential: a bound on possible slopes does not by itself prove that a
finite displacement can attain an extreme slope.

\subsection{Statement and quantifiers}
\label{red:statement}

Fix a rational requested gap $g>0$, absorb it into the tolerance scales by
$\eta=g\tau$, and write $\Phi(\eta,b)$ for the minimum total observable source
cost at that gap and floor $b$.  The capacity theorem identifies the
superlevel formulation with the equality-gap formulation and supplies
rational attaining responses.  The classes are the same
$\mathcal W_2$ and $\mathcal T_2$ as above: ordinary treewidth at most two,
and two independent three-arm stars, respectively.  The latter is not the
class of all graphs with two hidden variables.

For a comparison, put $h=\eta'-\eta$ and $\delta=b'-b$.  Given rational
$a,B\ge0$, impose
\begin{equation}
 \sum_{x}h_x=0,\qquad
 \frac12\sum_x|h_x|\le a,\qquad |h_x|\le B.
 \label{red:budget}
\end{equation}
Here $a$ is the amount of effective tolerance moved, counted once, and $B$
is the maximum change at one coordinate.  A raw tolerance-movement budget
$a_{\rm raw}$ becomes $a=ga_{\rm raw}$, and a raw coordinate cap is scaled
by the same factor.  Both endpoint vectors must be strictly positive; both
floors must be nonnegative.  The starting vector and starting floor are free.

\paragraph{The common numerical total is free.}
Conservation in~\eqref{red:budget} says that the two endpoint totals agree
within each comparison.  It does \emph{not} fix their common value $T$
across all comparisons.  In particular, the construction below scales the
starting vector and changes that common value.  It cannot prove the same
range for a prescribed numerical $T$, or at a prescribed starting vector.

Define
\begin{equation}
 \rho_j=\min\{B,(a-(j-1)B)_+\},\qquad j=1,2,3,4.
 \label{red:rho}
\end{equation}
If no coordinate cap is imposed, set $\rho=(a,0,0,0)$ instead.  Write
\begin{align}
 P_0&=6\rho_1+2\rho_2+2\rho_3+2\rho_4, &
 P_1&=7\rho_1+2\rho_2+2\rho_3+2\rho_4,\notag\\
 P_5&=7\rho_1+4\rho_2+2\rho_3, &
 P_{11}&=4\rho_1+3\rho_2+2\rho_3,\notag\\
 P_{23}&=3\rho_1+3\rho_2+\tfrac32\rho_3.
 \label{red:profiles}
\end{align}

\begin{theorem}[Conserved-total redistribution]
\label{red:range}
Conditional on the capacity and response-realization premises stated above,
let $\delta=d\ge0$ be rational.  Over all rational admissible starting
specifications and transfers satisfying~\eqref{red:budget}, the complete
range of
\[
 \Phi(\eta+h,b+d)-\Phi(\eta,b)
\]
is $[L_d,U_d]\cap\mathbb Q$, where
\begin{align}
 L_d&=\min\{-P_0,\ d-P_1,\ 5d-P_5\},\label{red:lower}\\
 U_d&=\max\{P_5+5d,\ P_{11}+11d,\ P_{23}+\tfrac{23}{2}d\}.
 \label{red:upper}
\end{align}
Both endpoints are attained with strictly positive tolerances and positive
starting and final floors.  For $\delta=-d$, the range is
$[-U_d,-L_d]\cap\mathbb Q$.  The sharp absolute bound for either prescribed
sign is $U_d$.  If only $|\delta|\le d$ is prescribed, the complete range is
$[-U_d,U_d]\cap\mathbb Q$.
\end{theorem}

The gap-zero case is separate.  A constant response at floor $b$ has total
$8b$ and belongs to $\mathcal W_2$, so the only change is $8\delta$.
Substituting $g=0$ into the positive-gap floor-slope law would solve a
different problem.

\subsection{The coefficient patterns that control finite changes}
\label{red:patterns}

We spell out the capacity information used in the proof, so that no complete
gradient-attainability catalogue is needed.  In this section only, number the complementary pairs from one to four:
\[
 (e_1,e_2,e_3,e_4)=(000,011,101,110),\qquad
 (\bar e_1,\bar e_2,\bar e_3,\bar e_4)=(111,100,010,001).
\]
This is an explicit reindexing of the four pairs in Section~\ref{cap:section}.
For either parity orientation $p\in\{0,1\}$, use the physical rows
$e_i\mathbin{\mathrm{xor}}p$ and $\bar e_i\mathbin{\mathrm{xor}}p$;
here $p=1$ flips the last bit.  In that orientation let
$\alpha_i=\eta_{e_i\mathbin{\mathrm{xor}}p}$,
$\beta_i=\eta_{\bar e_i\mathbin{\mathrm{xor}}p}$, and
$\Theta=\sum_x\eta_x$.  Set
\[
 w_k=\beta_k+\tfrac12\sum_i\alpha_i-\alpha_k.
\]
The unclipped alternative is the maximum of the thirteen affine forms
\begin{equation}
 5\Theta-4w_k,\quad
 4\Theta-4w_k+2b,\quad
 \Theta-w_k+8b\quad(k=1,\ldots,4),\qquad \Theta+8b.
 \label{red:unclipped-forms}
\end{equation}
There is one such alternative for each orientation.

For a clipped high row with index $k$, put $I=\{1,2,3,4\}\setminus\{k\}$ and
\[
 J_i=\beta_i+\sum_{j\in I\setminus\{i\}}\alpha_j,
 \quad G=\sum_{i\in I}J_i,\quad
 D=\sum_{i\in I}\alpha_i-\alpha_k.
\]
The clipped alternative is eligible when $b\le\beta_k$, and is the maximum
of the eight forms
\begin{equation}
 \begin{split}
 5G-7D+b,&\qquad (3G+23b)/2,\\
 5G-4J_r-3D+5b,&\qquad 2G-J_r+11b\quad(r\in I).
 \end{split}
 \label{red:clipped-forms}
\end{equation}
The capacity is the minimum of the two unclipped alternatives and the eight
eligible clipped alternatives.  This expands the compact unclipped maximum into thirteen affine selectors. It is not the thirteen outer terms of the published covering formula in Appendix~\ref{bridge:section}; the bridge proves the equivalence of the two optimized values. No new optimization domain has been introduced.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
Quantity & Section~\ref{cap:section} & Section~\ref{mod:section}
         & Section~\ref{red:section}\\
\midrule
Low/high tolerances & $A_i^\varepsilon,B_i^\varepsilon$ & $A_i,B_i$
                    & $\alpha_i,\beta_i$\\
Total & $T$ & $T$ & $\Theta$\\
Minimum pair demand & $m_\varepsilon$ & $\mu$ & $\min_iw_i$\\
Private demands & $J_{\varepsilon k,i}$ & $J_i$ & $J_i$\\
Demand sum & $G_{\varepsilon k}$ & $G$ & $G$\\
Demand minimum & $r_{\varepsilon k}$ & $G-u$ & $\min_{i\in I}J_i$\\
Signed clipped parameter & $d_{\varepsilon k}$ & $\theta$ & $D$\\
\bottomrule
\end{tabular}
\caption{Translation between the local price catalogues, within the same
physical paired orientation after the stated reindexing or simultaneous
pair permutation. Indices $0,\ldots,3$ become $1,\ldots,4$ here.}
\label{red:notation-key}
\end{table}

Symbols in individual proofs are local. The price lines
$\mathsf p,\mathsf q,\mathsf r,\mathsf v$ in
Lemma~\ref{mod:zero-floor} differ from ordinary $q$, which is a largest
tolerance in the envelope proof and $1-x$ in the limiting families.
The symbol $r$ can be a private index or a local family coordinate;
$s=T-M$ in the residual argument. The clipped parameter $D$ here is
distinct from the earlier capacity change $D$ and floor displacement $d$.

Expanding~\eqref{red:unclipped-forms}--\eqref{red:clipped-forms} gives the
patterns in Table~\ref{red:pattern-table}.  In the table, $k$ is the selected
root or clipped index, and $r\ne k$ is the selected minimum-$J$ index.
The notation ``other'' means all indices not specifically named.

\begin{table}[ht]
\centering\small
\begin{tabular}{llllr}
\toprule
Family & Low-row coefficients & High-row coefficients & Floor & Count\\
\midrule
$U_0$ & $7$ at $k$, $3$ other & $1$ at $k$, $5$ other & $0$ & $8$\\
$U_2$ & $6$ at $k$, $2$ other & $0$ at $k$, $4$ other & $2$ & $8$\\
$U_{8-}$ & $3/2$ at $k$, $1/2$ other & $0$ at $k$, $1$ other & $8$ & $8$\\
$U_{8+}$ & $1$ everywhere & $1$ everywhere & $8$ & $1$\\
$C_1$ & $7$ at $k$, $3$ other & $0$ at $k$, $5$ other & $1$ & $8$\\
$C_5$ & $7$ at $r$, $3$ other & $0$ at $k$, $1$ at $r$, $5$ other & $5$ & $24$\\
$C_{11}$ & $0$ at $k$, $4$ at $r$, $3$ other & $0$ at $k$, $1$ at $r$, $2$ other & $11$ & $24$\\
$C_{23}$ & $0$ at $k$, $3$ other & $0$ at $k$, $3/2$ other & $23/2$ & $8$\\
\bottomrule
\end{tabular}
\caption{Coefficient containment obtained by expanding the capacity formula.
The counts sum to $89$; this table alone makes no claim that every coefficient
vector is active on an open region. The tolerance-coordinate part also
appears in Table~\ref{mod:coefficient-table}.}
\label{red:pattern-table}
\end{table}

Let $\mathcal R$ be this finite set of coefficient vectors in $\mathbb Q^9$.
Lemma~\ref{cap:continuity} supplies continuity at clipping thresholds,
including simultaneous threshold ties. Together with the finite affine
catalogue, this is the continuity used in the following segment argument.

\begin{lemma}[Finite-change bound]
\label{red:segment}
For every admissible displacement $H=(h,\delta)$,
\[
 \min_{q\in\mathcal R}q\cdot H
 \le \Phi(\eta+h,b+\delta)-\Phi(\eta,b)
 \le \max_{q\in\mathcal R}q\cdot H.
\]
\end{lemma}
\begin{proof}
The segment $(\eta,b)+sH$, $0\le s\le1$, remains in the positive-tolerance,
nonnegative-floor domain.  The finite affine comparisons and eligibility
hyperplanes partition this segment into finitely many pieces.  On each piece
the capacity is affine with a coefficient vector from $\mathcal R$; if the
segment lies on a tie, choose either identical restriction.  Threshold
continuity joins the pieces.  The total change is the sum of their lengths
times their slopes, and every slope lies between the stated extreme dot
products.  No attainability assertion is needed for this upper/lower bound.
\end{proof}

\subsection{The conserved-transfer calculation}
\label{red:transport}

\begin{lemma}[Sorted transfer]
\label{red:sorted}
Let $c_1\ge\cdots\ge c_8$ be real coefficients.  The maximum of
$\sum_i c_ih_i$ over~\eqref{red:budget} is
\begin{equation}
 \sum_{j=1}^4(c_j-c_{9-j})\rho_j.
 \label{red:sorted-value}
\end{equation}
The minimum is the negative of this value.  Without a coordinate cap, replace
the right side by $a(c_1-c_8)$.
\end{lemma}
\begin{proof}
The positive and negative masses of $h$ agree; call their common value $t$.
If the positive support has $m$ coordinates, then
$t\le mB$ and $t\le(8-m)B$, hence $t\le4B$.
For a fixed $t$, the greatest positive contribution fills the largest
coefficients first, up to $B$ per coordinate.  Indeed, moving mass from a
smaller coefficient to an unsaturated larger one cannot decrease the value.
The greatest subtraction is avoided by filling the smallest coefficients
first on the negative side.  Each fill needs at most four coordinates, so
the two greedy fills can be chosen disjoint, including at ties.  They
therefore give an admissible transfer and attain their common upper bound.

The differences $c_j-c_{9-j}$ are nonnegative.  Increasing the permitted
mass cannot lower the maximum; at $t=\min(a,4B)$ the two fills are exactly
$\rho_1,\ldots,\rho_4$.  This proves~\eqref{red:sorted-value}.  A zero paired
difference need not use its allowance.  Negating the transfer gives the
minimum.  Without a cap, one donor and one recipient suffice.
\end{proof}

The sorting in Lemma~\ref{red:sorted} optimizes the transfer vector.  It is
\emph{not} an assertion that an arbitrary permutation of the eight physical
rows preserves the Boolean model.  The transfer constraint is invariant under
such a permutation, which is all the lemma needs.

Sorting each row of Table~\ref{red:pattern-table} gives:
\begin{center}
\begin{tabular}{lcc}
\toprule
Family & Four largest--smallest differences & Floor coefficient\\
\midrule
$U_0$ & $(6,2,2,2)$ & $0$\\
$U_2$ & $(6,2,2,2)$ & $2$\\
$U_{8-}$ & $(3/2,1/2,1/2,1/2)$ & $8$\\
$U_{8+}$ & $(0,0,0,0)$ & $8$\\
$C_1$ & $(7,2,2,2)$ & $1$\\
$C_5$ & $(7,4,2,0)$ & $5$\\
$C_{11}$ & $(4,3,2,0)$ & $11$\\
$C_{23}$ & $(3,3,3/2,0)$ & $23/2$\\
\bottomrule
\end{tabular}
\end{center}
Thus each family contributes $P+sd$ to the upper bound and $-P+sd$ to the
lower bound, where $s$ is its floor coefficient and $P$ its sorted-transfer
value.  For $U_{8-}$ this value is $P_0/4$, and for $U_{8+}$ it is zero.

For clarity, the required comparisons are recorded explicitly.  If a
coefficient vector has nonnegative prefix sums, its dot product with a
nonincreasing nonnegative $\rho$ is nonnegative: write it as a sum of those
prefix sums times $\rho_j-\rho_{j+1}$, with $\rho_5=0$.
The prefix sums for the five differences are
\begin{center}
\begin{tabular}{lc}
\toprule
Difference & Prefix sums\\
\midrule
$P_1-P_0$ & $(1,1,1,1)$\\
$P_5-P_1$ & $(0,2,2,0)$\\
$P_0-P_{11}$ & $(2,1,1,3)$\\
$P_0-P_{23}$ & $(3,2,5/2,9/2)$\\
$P_{11}-P_0/4$ & $(5/2,5,13/2,6)$\\
\bottomrule
\end{tabular}
\end{center}
They prove
\begin{equation}
 P_5\ge P_1\ge P_0,\qquad P_0\ge P_{11},P_{23},
 \qquad P_{11}\ge P_0/4.
 \label{red:dominance}
\end{equation}
For $d\ge0$, the upper candidates from $U_0,U_2,C_1$ are dominated by $C_5$;
those from $U_{8-},U_{8+}$ are dominated by $C_{11}$.  For the lower bound,
$U_2,U_{8-},U_{8+},C_{11},C_{23}$ are dominated by $U_0$.
The remaining expressions are exactly~\eqref{red:lower} and~\eqref{red:upper}.
Also
\[
 -L_d=\max(P_0,P_1-d,P_5-5d)\le P_5+5d\le U_d.
\]
This proves the universal range enclosure and the absolute upper bound.

\subsection{Five open regions give true positive attainers}
\label{red:attainment}

Only the families $U_0,C_1,C_5,C_{11},C_{23}$ survived the preceding comparison.
One active representative from each is enough for sharpness.  A transfer
budget does not distinguish physical coordinate names, so its sorted maximum
is the same for every member of a family.  This avoids importing the stronger
statement that all $89$ vectors are locally active.

Use orientation zero and the following five rational seeds, written in paired
tolerance coordinates.  All seed coordinates and floors are strictly positive.
\begin{center}\small
\begin{tabular}{llllr}
\toprule
Active family & $\alpha$ & $\beta$ & Floor $b$ & Capacity\\
\midrule
$U_0$ & $(1/2,1/2,1/2,1/2)$ & $(1/2,1,1,7/2)$ & $3$ & $36$\\
$C_1$ & $(1,1,1,1)$ & $(10,1,1,1)$ & $1/2$ & $63/2$\\
$C_5$ & $(1,1,1,1)$ & $(10,1,2,3)$ & $13/4$ & $233/4$\\
$C_{11}$ & $(1,1,1,1)$ & $(10,1,2,3)$ & $9/2$ & $141/2$\\
$C_{23}$ & $(1,1,1,1)$ & $(10,1,1,1)$ & $4$ & $119/2$\\
\bottomrule
\end{tabular}
\end{center}
For $U_0$ the selected root is $k=1$.  For every clipped seed the clipped
index is $k=1$, hence its physical high row is $111$; for $C_5,C_{11}$ the
selected minimum-$J$ index is $r=2$.

Here is the complete comparison with the other eligible capacity alternatives.
The symbols $U^{(0)},U^{(1)}$ denote the two orientations.
\begin{center}\small
\begin{tabular}{llll}
\toprule
Seed & $U^{(0)}$ & $U^{(1)}$ & Eligible clipped alternatives\\
\midrule
$U_0$ & $36$ & $40$ & $C_{001}=171/4$\\
$C_1$ & $77$ & $95$ & $C_{111}=63/2$; see below\\
$C_5$ & $92$ & $104$ & $C_{111}=233/4$\\
$C_{11}$ & $92$ & $104$ & $C_{111}=141/2$\\
$C_{23}$ & $77$ & $95$ & $C_{111}=119/2$\\
\bottomrule
\end{tabular}
\end{center}
At the $C_1$ seed all eight clipped rows are eligible.  Besides $111$, their
values are $153/2$ at $001,010,100$; $185/2$ at $011,101,110$; and $189/2$
at $000$.  At the other seeds all unlisted clipped rows are strictly ineligible.
The four compact forms of the selected clipped alternative are respectively
\[
\begin{array}{c|rrrr}
C_1&63/2&59/2&41/2&77/4\\
C_5&197/4&233/4&227/4&443/8\\
C_{11}&101/2&129/2&141/2&279/4\\
C_{23}&35&47&59&119/2.
\end{array}
\]
The selected entry is a strict maximum in each row.  For $C_5,C_{11}$,
$J=(3,4,5)$ has a unique minimum; the root minimizing $w_k$ at the $U_0$ seed
is also unique.  The three compact $U_0$ forms there are $(36,34,32)$.
Together with the strict gate and inter-alternative comparisons, these facts
prove that each selected coefficient vector is the actual capacity gradient
on an open homogeneous region containing its seed.  These small rational
comparisons are included in the support as explicit data and a diagnostic;
they are not a sampled claim about an undisplayed parameter region.

For completeness, the passage from a local region to an arbitrary finite
displacement is elementary.  Write its finitely many strict homogeneous
comparisons as $\ell\cdot q>0$ at the seed $q=(\eta,b)$.  Include positivity
of all nine coordinates, all gate signs, the selected form's comparisons
within its alternative, and one strictly larger affine form from each other
eligible alternative.  Given any rational $H=(h,\delta)$, choose
\begin{equation}
 \lambda=1+\max_{\ell}
       \frac{|\ell\cdot H|}{\ell\cdot q}.
 \label{red:scale}
\end{equation}
For $0\le s\le1$,
\[
 \ell\cdot(\lambda q+sH)
 \ge\lambda\ell\cdot q-|\ell\cdot H|>0.
\]
The whole translated segment stays in the same region.  Thus its capacity
change is exactly the selected coefficient vector dotted with $H$.
Both endpoint tolerances and floors are positive, and the original capacity
theorem supplies rational exact-gap response tables there.

Choose a family attaining~\eqref{red:upper} or~\eqref{red:lower}; sort its
representative's coefficients and use the maximizing or minimizing transfer
from Lemma~\ref{red:sorted}.  Append the prescribed floor displacement and
apply~\eqref{red:scale}.  This gives an actual rational endpoint pair at each
extreme.  All movement and coordinate constraints concern $h$ and are
unchanged by the choice of the large starting point.  That is precisely
where the freedom of the common numerical total is used.

Finally, interpolate the minimizing and maximizing before/after pairs
simultaneously.  Conservation is linear; the mass ball, coordinate box,
positive endpoint conditions and nonnegative floor conditions are convex.
The floor difference remains exactly $d$.  The capacity difference along
this path is continuous and rational piecewise affine, so it takes every
intermediate value.  For a rational desired value, either an affine piece
has nonzero rational slope and gives a rational path parameter, or the piece
is constant and contains a rational parameter.  This proves the rational
interval assertion, not merely its real analogue.

Interchanging the two endpoints proves the negative-floor-change statement.
When $|\delta|\le d$, the positive-floor envelopes increase with $d$;
the intervals for $+d$ and $-d$ both contain zero and together cover
$[-U_d,U_d]$.  Theorem~\ref{red:range} follows.

\subsection{A three-transfer saturation and the uncapped case}
\label{red:corollaries}

When $a\ge3B$, the first three fills equal $B$.  The upper profiles have no
fourth term, so
\begin{equation}
 U_d=\max\{13B+5d,\ 9B+11d,\ 15B/2+23d/2\}.
 \label{red:saturation}
\end{equation}
An upper extremizer may omit the fourth positive and negative fill, and
therefore uses at most three donors and three recipients.  This is an
existence statement, not a description of all extremizers.  The lower
endpoint can continue to decrease because $P_0$ and $P_1$ retain their
fourth terms.

With unchanged floor, the sharp signed range is $[-P_5,P_5]$.  Without a
coordinate cap it is $[-7a,7a]$; since the effective $\ell_1$ change is $2a$,
the sharp conserved-total $\ell_1$ coefficient is $7/2$.  More generally,
without that cap,
\[
 U_d=\max\{7a+5d,\ 4a+11d,\ 3a+23d/2\},\qquad
 L_d=\min\{-6a,d-7a\}.
\]
These endpoint statements allow the base total to vary.  The fixed numerical
total $T$ laws elsewhere in this paper answer the distinct, more constrained
question and do not follow by an unrestricted scaling argument.

\section{Scope, further extensions, and assurance}
\label{scope:assurance}

\subsection{Scope and further directions}
The results concern separately optimized ternary boundary responses with
nonnegative absolute costs at ordinary treewidth at most two. The literal
two-star comparison class, positive tolerance domain, rational attainment
parameters and observable floors are essential conventions. The conserved
but freely chosen total and the prescribed numerical total are different
optimization problems. A sharp bound uniform over an unchanged common
floor need not be sharp at every individually prescribed positive floor.
Zero tolerances occur only in the declared scalar completion.

General fixed-total laws with both an active coordinate-change cap and a
changing floor are not classified here. Existing finite query procedures
and complementary floor-only results are retained in the investigation
record; they are not silently identified with the closed laws proved in
this paper. No classification of all extremizers, practical polynomial-time
algorithm, primitive-cell-noise result or unrestricted two-hidden-topology
claim is made. These scope boundaries do not require a further discovery
campaign to finish the present contribution.

\subsection{Research standard, status and verification}
Preparation and assurance reporting follow AIM-R v2.6 Accepted\cite{aimr}.
The principal results have conditional candidate status, supported by the
printed arguments and focused exact checks. The published capacity theorem
and its named graph, response and distance premises remain genuine imports;
their publication is not independent verification. The compact/public
formula bridge, threshold continuity and the fixed-total modulus mechanism
are explained mathematically rather than inferred from sampled outputs.

A fresh-context AI reviewer read the integrated mathematical draft and
both appendices from the supplied package. Minor domain, notation and
support-description findings were corrected and rechecked at their exact
scope. This is prospective assessment of specialist understandability,
not human examination. The accompanying Public Research
Assurance Record and Verification and Reproducibility Report identify the
exact edition coverage, later package checks and remaining assumptions.
The claim map separates mathematical status from review and publication.

\subsection{AI assistance and actual human assessment}
OpenAI Codex/GPT systems contributed to the mathematics, software and
exposition. Claude (Anthropic) provided adversarial AI review of an earlier
edition. The supporting report documents the review's scope, findings and
limitations.
AI reviews are not
human examination, authorship, endorsement or proof certification.

Robert Barritz selected the project and scope, commissioned checks and
reviews, and retains responsibility for any authorized release and
corrections. His project reading is non-specialist reading. No human
mathematician has examined this work. No proof-assistant formalization is supplied.

\subsection{Tools and computational resources}
\paragraph{Tool and Computational Resource Disclosure.}
The focused checks use standard-library Python rational arithmetic and
Node.js integer arithmetic. They verify printed examples, finite formula
comparisons, retained coefficient identities and complete one-parameter
affine arrangements for the stated sharpness families. The written proof
supplies the universal domain and case arguments. Historical exploratory
solvers are not premises of those analytical proofs. Reproduction of the
focused checks needs no accelerator, solver, network service or external
AI conversation. Host limits and exact runs are in the subordinate report.
The separate reviewer implementation also uses optional SciPy/HiGHS LP
comparisons. Those are floating-point diagnostics under the imported
premises, not exact certificates; the core exact route does not require
that optional solver.

\subsection{Reproducibility and supporting material}
The accompanying archive
\texttt{RT\_CAPACITY\_REDISTRIBUTION\_20261026\_V5\_SUPPORT.zip}
is linked with this article through the deposit DOI
\url{https://doi.org/10.5281/zenodo.23654157}. It contains this article, its source,
claim/dependency map, Public Research
Assurance Record, Control Sheet and \emph{Verification and Reproducibility
Report} at \texttt{support/VERIFICATION\_REPORT.md}. Begin with its
\texttt{README.md} and reproduction guide. Integrity, illustrative checks
and the full retained exact diagnostic route are separately labelled.
The analytical arguments and imported premises remain necessary even when
every finite diagnostic passes. The article and its support are identified
by edition and exact file hashes in that record. A checksum establishes
identity, not mathematical correctness.

\subsection{Reuse and declarations}
Original text and software are offered under CC0~1.0, subject to retained
third-party rights and notices. This work received no external funding.
The author declares no relevant financial or competing interests.
The cited research remains credited to its authors.

\subsection{Corrections}
Reports should identify the edition and affected statement and use the
public feedback form \url{https://tally.so/r/XxVr7O}. Released versions will
be preserved and substantive corrections linked to the affected edition.
The response and investigation duties of AIM-R apply; a credible report
that a load-bearing argument cannot be followed is a material report,
even if the claim is believed correct.

\appendix
% Publication-style appendix fragment. Root calls \appendix, if desired.
\section{The compact and published unclipped formulas}
\label{bridge:section}

This appendix explains the algebraic simplification used in
Section~\ref{cap:section}. The published unclipped formula eliminates a
variable from a covering problem. The compact formula identifies three
lower bounds and attains their maximum by interval allocation. Both
solve exactly the same fixed-parity problem. Comparing their optimized
values is more informative than seeking cancellations among thirteen
displayed terms.

All notation in this appendix is local to one fixed parity orientation.
Suppress \(\varepsilon\), and let \(A_i,B_i>0\) be the paired effective
tolerances. Retain the floor \(b\ge0\), total \(T\) and demands
\(w_i\) from Section~\ref{cap:section}; write
\(m=\min_iw_i\) and \(R=T-m\). The
scalar statements below hold for real parameters; their constructions
are rational when the data are rational.
We will use \(m\le T/4\), \(R\ge3T/4\), \(T\le2R\), and
\(w_i\le R\). The first two follow from \(\sum_iw_i=T\).
For an index other than a minimum-demand index, the last inequality
follows because the other two demands have positive sum; at a minimum
index it follows from \(m\le T/4\). The third follows from the second.

\subsection{One feasible problem, before and after reallocation}
\label{bridge:domain}

Write low and high response entries as \(u_i,v_i\), paired by
complementation, and set
\[
 E=\sum_i u_i,\qquad O=\sum_i v_i,\qquad
 z_i=u_i+v_i,\qquad S=E+O=\sum_i z_i.
\]
The fixed-parity unclipped problem minimizes \(S\) under the following
conditions:
\begin{align}
 &u_i,v_i\ge b,\qquad v_i\ge B_i,                     \label{bridge:rows}\\
 &E\le O\le2E,\qquad z_i\le E,                       \label{bridge:cone}\\
 &z_i+z_j\ge E+w_i+w_j\quad(i<j),                     \label{bridge:squares}\\
 &\text{some }r\text{ satisfies }\quad
 \sum_{j\ne r}\max(0,v_j-u_r,v_r-u_j)\le E-2u_r.
                                                               \label{bridge:center}
\end{align}
The pair constraint is equivalently
\(v_i+v_j-u_k-u_l\ge B_i+B_j+A_k+A_l\), with complementary
indices \(k,l\). Its positive right side makes every alternating
face strict. The last condition requires an actual admitted center;
the center is allowed to vary.
Here ``low'' refers to the parity total \(E\le O\), not to a
pointwise comparison between every low and every high entry.

For the network meaning of these inequalities we use the precise
published premises. Strict majority tables are width-two realizable
exactly when \eqref{bridge:center} holds, and an admitted center gives
a nonnegative Sun realization
\cite[Theorem~12.13 and Lemma~12.12]{compression}.
The weighted-distance formula and unclipped reduction are
\cite[equations~(10) and~(12)]{acap}. They say that
\eqref{bridge:squares} is exactly the distance-superlevel condition
in the unclipped case. These are representation and distance premises,
not conclusions inferred from a capacity computation. The algebraic
comparison below does not reprove them. In particular, it does not
replace two independent stars by arbitrary two-hidden-bit graphs.

\begin{lemma}[Necessary pair-sum bounds]\label{bridge:guards-necessary}
Every table satisfying \eqref{bridge:center} obeys
\begin{equation}
 z_i\ge O-E=S-2E\qquad\text{for every }i.              \label{bridge:guards}
\end{equation}
\end{lemma}
\begin{proof}
Let \(r\) be an admitted center. Selecting \(v_j-u_r\) in every
maximum of \eqref{bridge:center} gives
\(O-v_r\le E+u_r\), which is \eqref{bridge:guards} at \(r\).
For \(i\ne r\), select \(v_r-u_i\) in the \(j=i\) term and
\(v_j-u_r\) in the other two terms. This gives
\(O-v_i\le E+u_i\). A selected branch need not be nonnegative:
each maximum is at least that branch regardless of its sign.
\end{proof}

Put \(\ell_i=b+\max(b,B_i)\). Consider the following polyhedron in
\((E,z)\), with \(S=\sum_i z_i\):
\begin{equation}
\begin{split}
 E&\ge4b,\qquad z_i\ge\ell_i,\\
 z_i+z_j&\ge E+w_i+w_j\quad(i<j),\\
 z_i&\ge S-2E\quad(i=0,1,2,3).
\end{split}                                                     \label{bridge:polyhedron}
\end{equation}
Every original feasible table projects into this polyhedron. The
converse is an allocation statement, rather than a membership claim
about the original table.

\begin{lemma}[Recovering the individual costs]
\label{bridge:guard-sufficiency}
Every point of \eqref{bridge:polyhedron} can be allocated as
\(z_i=u_i+v_i\), with low total \(E\), to satisfy
\eqref{bridge:rows}--\eqref{bridge:center}. Its minimum entry is
exactly \(b\). Rational data admit a rational allocation.
\end{lemma}
\begin{proof}
Choose \(r\) minimizing \(z_r\) and set \(u_r=b\). For \(j\ne r\),
we need
\begin{equation}
 b\le u_j\le z_j-\max(b,B_j),\qquad
                       \sum_{j\ne r}u_j=E-b.          \label{bridge:reallocate}
\end{equation}
Each interval is nonempty because \(z_j\ge\ell_j\), and its lower
endpoints sum to \(3b\le E-b\). Sum the three pair inequalities
among indices other than \(r\). Since
\(w_i+w_j=B_i+B_j+A_k+A_l\), their sum gives
\[
 \sum_{j\ne r}z_j\ge\frac32E+\sum_{j\ne r}B_j+
                     \frac12\left(3A_r+\sum_{j\ne r}A_j\right).
\]
Using \(\max(b,B_j)\le b+B_j\), the upper endpoints in
\eqref{bridge:reallocate} sum to at least
\(3E/2-3b\ge E-b\). Starting at the lower endpoints and filling
successive intervals therefore reaches the required total. Define
\(v_i=z_i-u_i\). The selected pair \(r\) obeys the high threshold
as well, since \(z_r\ge b+\max(b,B_r)\).

As \(v_j\ge b\) and \(z_r\le z_j\),
\[
 \max(0,v_j-b,v_r-u_j)
       =\max(z_j,z_r)-u_j-b=z_j-u_j-b.
\]
Summing over \(j\ne r\) yields
\(S-z_r-E-2b\le E-2b\), by the guard for \(r\). This is the
actual center condition \eqref{bridge:center}.

It remains to recover \eqref{bridge:cone}. Fix an index \(i\), choose
two other indices \(j,k\), and call the fourth \(l\). Their positive
pair demand gives \(z_j+z_k>E\). The guard for \(l\) gives
\(z_i+z_j+z_k\le2E\), so \(z_i<E\). Adding all six pair
inequalities gives \(S\ge2E+T>2E\). A guard and \(z_i<E\)
then give \(S<3E\). Thus \(E<O<2E\) and \(z_i<E\).
All steps preserve rationality.
\end{proof}

The minimum of the original problem is consequently the minimum of
\(S\) over \eqref{bridge:polyhedron}. The lemma does not say that
its four guards test membership of a table whose pair costs have not
been redistributed.

\subsection{Three lower bounds and one attaining allocation}
\label{bridge:compact-proof}

\begin{proposition}[The compact unclipped value]
\label{bridge:compact-value}
The minimum in \eqref{bridge:polyhedron} is
\begin{equation}
 U_3=\max\{5T-4m,\ 2b+4(T-m),\ 8b+T+(-m)_+\}.        \label{bridge:U3}
\end{equation}
It has an allocation with an actual center, exact floor \(b\) and
weighted distance exactly one. Rational inputs give a rational
attainer.
\end{proposition}
\begin{proof}
We first explain the three lower bounds. Write
\[
 h=E/2,\qquad z_i=h+w_i+s_i,\qquad Z=\sum_i s_i.
\]
The pair constraints give \(s_i+s_j\ge0\). Consequently \(Z\ge0\),
and the sum of the three residuals outside any one index is
nonnegative. The objective is
\begin{equation}
 S=4h+T+Z.                                           \label{bridge:total-residual}
\end{equation}
Choose \(k\) with \(w_k=m\). Its guard says
\[
 h\ge T-m+Z-s_k\ge R,
\]
while \(E\ge4b\) gives \(h\ge2b\). Thus
\begin{equation}
 S\ge4R+T=5T-4m.                                    \label{bridge:first-bound}
\end{equation}
Also \(z_k\ge2b\) gives \(s_k\ge2b-h-m\), and \(Z\ge s_k\).
Substitution in \eqref{bridge:total-residual} gives
\begin{equation}
 S\ge3h+T+2b-m\ge4R+2b.                             \label{bridge:second-bound}
\end{equation}

For the last bound, take the allocation in
Lemma~\ref{bridge:guard-sufficiency}, and write
\(u_i=b+x_i\), \(v_i=b+y_i\), with \(x_i,y_i\ge0\). Its square
constraints imply
\[
 y_i+y_j\ge x_k+x_l+w_i+w_j\ge w_i+w_j.
\]
If every \(w_i\ge0\), summing the six constraints gives
\(\sum_i y_i\ge T\). If one \(w_k=m<0\), sum the three
constraints among the other indices to get
\(\sum_{j\ne k}y_j\ge T-m\). In both cases,
\begin{equation}
 S\ge8b+\sum_i y_i\ge8b+T+(-m)_+.                   \label{bridge:third-bound}
\end{equation}
These prove the lower bound \eqref{bridge:U3} for every feasible
point, not merely for a selected center or family.

For attainment choose a minimum-demand index \(k\) and define
\begin{equation}
 h=\max(R,2b),\qquad s=(2b-h-m)_+,\qquad
 z_i=h+w_i+s\mathbf1_{\{i=k\}}.                     \label{bridge:construction}
\end{equation}
Here \(s\) is a single nonnegative correction, distinct from the
residuals \(s_i\) used for the lower bounds. Set \(u_k=b\) and
allocate the other three lows by
\begin{equation}
 b\le u_j\le z_j-\max(b,B_j),\qquad
                      \sum_{j\ne k}u_j=2h-b.         \label{bridge:fill}
\end{equation}
Then let \(v_i=z_i-u_i\). We verify the interval allocation and
the original center, so that no feasibility condition is hidden in
the construction.

First, \(z_j\ge2b\): for \(j\ne k\), use \(w_j>0\) and
\(h\ge2b\); for \(j=k\), this is the definition of \(s\).
Put \(\delta_i=A_i-\frac12\sum A\), so \(w_i=B_i-\delta_i\).
Since \(m\le w_i\),
\[
 \frac R2\ge\frac{T-w_i}{2}>\delta_i,
 \quad
 \frac{T-w_i}{2}-\delta_i
   =\frac12\sum_{j\ne i}B_j+
      \frac34\sum_jA_j-\frac12A_i>0.
\]
Moreover \(h=\max(R,2b)\ge b+R/2\). Hence
\(z_i\ge h+w_i\ge b+B_i\), and therefore
\(z_i\ge b+\max(b,B_i)\). Every interval in
\eqref{bridge:fill} is nonempty, and the \(k\)th high threshold
also holds.

The lower endpoints sum to \(3b\le2h-b\). Since
\(\sum_{j\ne k}z_j=3h+R\), their upper sum is enough precisely
when
\begin{equation}
 \sum_{j\ne k}\max(b,B_j)\le h+R+b.                 \label{bridge:room}
\end{equation}
For every \(j\), choose \(i\ne j\). Then
\[
 T-w_i-B_j=\frac12\sum A+A_i+\sum_{l\ne i,j}B_l\ge0,
\]
so \(B_j\le T-w_i\le R\). Also \(T\le2R\), \(h\ge R\), and
\(h\ge2b\). Expand the left side of \eqref{bridge:room} by the
number of indices choosing the \(B\)-branch. The four possible
types are bounded as follows:
\[
\begin{array}{ll}
 3b\le h+R+b,&
 2b+B_j\le h+R+b,\\
 b+B_j+B_l\le b+T\le h+R+b,&
 \displaystyle\sum_{j\ne k}B_j\le T\le h+R+b.
\end{array}
\]
This proves \eqref{bridge:room}, and successive filling proves
\eqref{bridge:fill}.

The selected \(k\) minimizes \(z_i\). If \(m\ge0\), then \(s=0\).
If \(m<0\), then \(s\le-m\), hence
\(m+s\le0<w_j\) for \(j\ne k\). Every \(z_i\le2h\): use
\(w_j\le R\le h\) outside \(k\), and
\(m+s\le\max(m,0)\le h\) at \(k\). The totals satisfy
\[
 E=2h,\qquad O=2h+T+s.
\]
If \(s=0\), then \(T\le2R\le2h\). If \(s>0\), then
\(T+s=R+2b-h\le2b\le h\). Thus \(E<O\le2E\), and the full
cone holds. At the proposed center,
\begin{align*}
 \sum_{j\ne k}\max(0,v_j-b,v_k-u_j)
   &=\sum_{j\ne k}(v_j-b)\\
   &=h+R-2b\le2h-2b=E-2u_k.
\end{align*}
We used \(z_j\ge z_k\), \(v_j\ge b\), and \(u_k=b\).
This verifies an actual admitted center.

All square discrepancies meet their demands. In any pair not containing
\(k\), the correction in \eqref{bridge:construction} is absent,
so its square inequality is tight. On that pair the full weighted
ratio is one. Each shortened ratio is at most one because the other
high cost meets its threshold. The exact weighted-distance formula
therefore gives global distance one. The minimum entry is exactly
\(b\), since \(u_k=b\).

Finally, the constructed total is \(4h+T+s\). If \(m\ge0\), it is
\(5T-4m\) up to \(b=R/2\), and \(8b+T\) thereafter; the
middle price in \eqref{bridge:U3} is dominated in both ranges.
If \(m<0\), then \(R>T\), and
\begin{equation}
 4h+T+s=
 \begin{cases}
  5T-4m,&0\le b\le T/2,\\
  2b+4R,&T/2\le b\le R/2,\\
  8b+T-m,&b\ge R/2.
 \end{cases}                                                    \label{bridge:three-regimes}
\end{equation}
These are exactly the active pieces of \eqref{bridge:U3}; all joins
are included. Every step uses rational arithmetic on rational data.
\end{proof}

\subsection{The thirteen-term expression and its elimination}
\label{bridge:published-proof}

To identify the formula in \cite[equations~(39)--(40)]{acap}, sort
\(\ell_{[1]}\ge\cdots\ge\ell_{[4]}\), and define
\begin{align}
 \alpha_0&=\sum_i\ell_i,\nonumber\\
 \alpha_1&=\max\Bigl\{8b,\ 4\max_i(T-w_i),\nonumber\\
 &\hspace{2em}2\max_{i<j}(T-w_i-w_j+\max(\ell_i,\ell_j)),
    \ell_{[1]}+\ell_{[2]}+\ell_{[3]}\Bigr\},\nonumber\\
 \alpha_2&=\ell_{[1]}+\ell_{[2]},\nonumber\\
 \alpha_3&=\max\{2\max_{i<j}(T-w_i-w_j),\ \max_i\ell_i\},
                   \qquad\alpha_4=0,\nonumber\\
 \beta_1&=2\max_{i<j}(T-w_i-w_j+\ell_i+\ell_j),\nonumber\\
 \beta_3&=4\max_i(T-w_i+\ell_i).                     \label{bridge:coefficients}
\end{align}
These letters are formula coefficients, not tolerance banks or response
costs. The published alternative has thirteen outer terms:
\begin{equation}
 U_{13}=\max\left\{
 \alpha_0,\ \max_{1\le q\le4}(\alpha_q+qT),\
 \max_{\substack{p\in\{1,3\}\\1\le q\le4}}
             \frac{p\alpha_q+q\beta_p}{p+q}\right\}.              \label{bridge:U13}
\end{equation}
The nested maxima in \eqref{bridge:coefficients} are part of the
coefficient definitions. We now show that \eqref{bridge:U13} solves
\eqref{bridge:polyhedron}, so its equality with \eqref{bridge:U3}
has an explicit mathematical reason.

Set
\[
 h=E/2,\qquad \Theta=S-2E,\qquad z_i=h+w_i+\xi_i.
\]
The conditions in \eqref{bridge:polyhedron} become
\begin{equation}
\begin{split}
 &h\ge2b,\qquad \xi_i+\xi_j\ge0,\\
 &\xi_i\ge L_i:=\max(\Theta,\ell_i)-h-w_i,
       \qquad \sum_i\xi_i=\Theta-T.
\end{split}                                                     \label{bridge:cover-system}
\end{equation}

\begin{lemma}[A four-variable covering problem]
\label{bridge:signed-cover}
For arbitrary real lower bounds \(L_i\), the least sum of
\(\xi_i\ge L_i\) with \(\xi_i+\xi_j\ge0\) is
\begin{equation}
 D(L)=\max\{0,\ \max_iL_i,\ \max_{i<j}(L_i+L_j),\ \sum_iL_i\}.
                                                               \label{bridge:cover-value}
\end{equation}
Every larger sum is attainable, rationally if the data are rational.
\end{lemma}
\begin{proof}
Two disjoint pair constraints show that the total is nonnegative.
The sum of the three coordinates outside any singleton is nonnegative,
by summing their three pair constraints and dividing by two.
The complement of a specified pair has nonnegative sum as well.
These facts give the zero, singleton and pair bounds in
\eqref{bridge:cover-value}; the all-coordinate bound is immediate.

For attainment sort \(L_1\ge\cdots\ge L_4\). If \(L_2\le0\), use
\((\max(L_1,0),0,0,0)\). If \(L_4\ge0\), use the lower bounds
themselves. In the remaining case put
\(v=\min(-L_4,\max(L_3,0))\), and use
\[
 (L_1,L_2,\max(L_3,v),-v).
\]
Its pair sums are nonnegative. When \(L_3\le0\) or
\(L_3\le-L_4\), its total is \(L_1+L_2\); otherwise its total
is \(\sum_iL_i\). These are the corresponding maxima in
\eqref{bridge:cover-value}. Undo the sorting. Adding a nonnegative
surplus to one coordinate attains every larger sum.
\end{proof}

It follows that \eqref{bridge:cover-system} is feasible exactly when
\(\Theta\ge T\), \(D(L)\le\Theta-T\), and \(h\ge2b\).
Write \(V=4h+\Theta=S\). Expanding these inequalities by their
singleton, pair, all-coordinate and floor terms gives the following
lines:
\begin{align*}
 V&\ge4(T-w_i)+\Theta,
       &V&\ge4(T-w_i+\ell_i)-3\Theta,\\
 V&\ge2(T-w_i-w_j)+3\Theta,
       &V&\ge2(T-w_i-w_j+\max(\ell_i,\ell_j))+\Theta,\\
 V&\ge2(T-w_i-w_j+\ell_i+\ell_j)-\Theta,
       &V&\ge8b+\Theta,\\
 V&\ge\sum_i\max(\Theta,\ell_i).
\end{align*}
The last maximum expands into
\[
 \sum_i\ell_i,\quad
 \ell_{[1]}+\ell_{[2]}+\ell_{[3]}+\Theta,\quad
 \ell_{[1]}+\ell_{[2]}+2\Theta,\quad
 \ell_{[1]}+3\Theta,\quad4\Theta.
\]
There are no missing triple lower-bound terms: the four-variable
cover lemma already includes every necessary term. Grouping these
lines by slope shows that the minimum feasible objective for fixed
\(\Theta\ge T\) is exactly
\begin{equation}
 \begin{split}
 \max\{&\alpha_0,\alpha_1+\Theta,\alpha_2+2\Theta,
       \alpha_3+3\Theta,\\
      &4\Theta,\beta_1-\Theta,\beta_3-3\Theta\}.
 \end{split}                                       \label{bridge:seven-lines}
\end{equation}

Pair an increasing line \(\alpha_q+q\Theta\) with a decreasing
line \(\beta_p-p\Theta\). Their weighted average gives the constant
\((p\alpha_q+q\beta_p)/(p+q)\). The boundary \(\Theta\ge T\)
gives \(\alpha_q+qT\). Together with \(\alpha_0\), these are
the thirteen lower bounds in \eqref{bridge:U13}.

Conversely let \(V=U_{13}\), and choose
\[
 \Theta=\max\left(T,\beta_1-V,\frac{\beta_3-V}{3}\right).
\]
For every \(q=1,\ldots,4\), each term in this maximum is at most
\((V-\alpha_q)/q\), by the boundary and weighted-average terms
of \eqref{bridge:U13}. Thus all seven lines in
\eqref{bridge:seven-lines} are at most \(V\). Set
\(h=(V-\Theta)/4\); the cover lemma produces \(\xi\) with the
required sum, and Lemma~\ref{bridge:guard-sufficiency} recovers an
actual table. The minimum of \eqref{bridge:polyhedron} is therefore
\(U_{13}\).

\begin{corollary}[Equality of the two formulas]
\label{bridge:identity}
For every positive real \(A_i,B_i\) and \(b\ge0\),
\(U_{13}=U_3\). The identity holds separately for each parity
orientation, before minimization over parities or clipped cases.
\end{corollary}
\begin{proof}
Both expressions have just been shown to be the exact minimum of
\(S\) over \eqref{bridge:polyhedron}.
\end{proof}

The proof uses only a finite covering lemma and explicit allocation.
It does not depend on a numerical parameter search or a finite list of
sample inputs. Exact-rational diagnostics of the formulas and
constructions are recorded in the supporting verification report;
they corroborate the implementation rather than proving this identity.

\CommonFloorConstructionAppendix

\end{document}